\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={A power saving for the thin part of irreducible congruence arithmetic locally symmetric spaces}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\kk}{\mathfrak{k}}
\newcommand{\Ok}{\mathcal{O}_k}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Mat}{\mathrm{M}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\thin}[1]{\mathcal{T}(#1)}
\newcommand{\good}[2]{\mathcal{G}_{#1}(#2)}
\newcommand{\E}[1]{E(#1)}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\lean}[1]{\texttt{#1}}
\begin{document}

\title[A power saving for the thin part]{A power saving for the thin part of irreducible congruence arithmetic locally symmetric spaces}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
Let $G$ be a connected adjoint semisimple Lie group without compact factors and $X=G/K$ its symmetric space, with Haar measure normalized through the compact dual and with a fixed $G$-invariant Riemannian metric. For a lattice $\Gamma\subset G$ let $M=\Gamma\backslash X$, let $V=\vol(M)$, and let $M_{\le R}$ be the set of points $\Gamma x$ such that $d(x,\gamma x)\le 2R$ for some $\gamma\ne 1$ in $\Gamma$. We prove that there are $\alpha,\beta,V_0>0$, depending only on $G$ and the metric, such that every irreducible congruence arithmetic lattice $\Gamma\subset G$ with $V\ge V_0$ satisfies $\vol(M_{\le\beta\log V})\le V^{1-\alpha}$. Torsion is allowed, $\Gamma$ may be uniform or nonuniform, and the degree of the trace field is unrestricted. This proves the conjecture of Fr\k{a}czyk, Hurtado and Raimbault for irreducible lattices. The proof combines an effective reduction, driven by a uniform spectral gap obtained from a contracting random walk, with a bound in large degree and an arithmetic estimate. The arithmetic estimate counts orbits of short spanning families of elements of $\Gamma$. It saves a power of the index of $\Gamma$ in a natural overgroup and converts this into a power saving in $V$ through a lower bound for the covolume read off from one torus packet or, in dimension three, from integral quaternions. The argument uses neither the adelic trace formula nor Prasad's volume formula. All results have been formalized in Lean.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
Let $G$ be a semisimple Lie group, $K$ a maximal compact subgroup and $X=G/K$ the associated symmetric space. For a lattice $\Gamma\subset G$ the quotient $M=\Gamma\backslash X$ is a locally symmetric orbifold of finite volume $V=\vol(M)$. Its $R$-thin part $M_{\le R}$ consists of the points at which the injectivity radius is at most~$R$, that is, the points $\Gamma x$ for which some nontrivial element of $\Gamma$ moves $x$ by at most a constant multiple of~$R$. A sequence of such quotients converges to $X$ in the sense of Benjamini and Schramm when $\vol((M_n)_{\le R})/\vol(M_n)\to 0$ for every fixed~$R$. Convergence of this kind controls the asymptotic behavior of Betti numbers and of multiplicities of automorphic representations~\cite{ABBGNRS,FHR26}.

When $G$ has property~(T) and real rank at least two, Ab\'ert, Bergeron, Biringer, Gelander, Nikolov, Raimbault and Samet proved that every sequence of quotients by pairwise nonconjugate irreducible lattices converges to~$X$~\cite[Theorem~1.5]{ABBGNRS}. In rank one this fails for general lattices, and one restricts to arithmetic lattices defined by congruences. The same authors treated congruence subgroups of one fixed cocompact arithmetic lattice~\cite[Theorem~1.12]{ABBGNRS}. Raimbault asked whether sequences of maximal irreducible arithmetic lattices in a fixed group always converge~\cite[Section~1.1.2]{Rai17}. Fr\k{a}czyk proved this for torsion-free congruence arithmetic lattices in $\mathrm{PGL}_2(\R)$ and $\mathrm{PGL}_2(\C)$~\cite{Fra21}, and Fr\k{a}czyk and Raimbault removed the restriction on torsion~\cite[Theorem~A]{FR19}. Fr\k{a}czyk, Hurtado and Raimbault then settled the question for every semisimple $G$: any sequence of pairwise nonconjugate congruence arithmetic lattices in $G$ converges to~$X$~\cite[Theorem~A]{FHR26}.

The quantitative question is how fast the thin part shrinks. In 2016 Fr\k{a}czyk conjectured a power saving $\vol(M_{<R})\ll_R V^{1-\delta}$ at each fixed radius for uniform congruence arithmetic lattices~\cite[Conjecture~1.5]{Fra16}. In February 2022 Fr\k{a}czyk, Hurtado and Raimbault stated a stronger form in which the radius grows logarithmically with the volume~\cite[Conjecture~1.1]{FHR22a}, and in February 2026 they restated it as ``the best possible quantitative refinement'' of their convergence theorem~\cite[Section~1.3.1]{FHR26}:

\begin{quote}
Let $G$ be a semisimple Lie group. There exists $\alpha,\beta>0$ such that for any congruence arithmetic lattice $\Gamma$ in $G$ and $M=\Gamma\backslash X$ the following holds $\vol(M_{\le\beta\log\vol(M)})\le\vol(M)^{1-\alpha}$. \cite[Conjecture~1.1]{FHR26}
\end{quote}

They describe their own quantitative results as ``much weaker (in different ways each) than what would be needed to address this conjecture''~\cite[Section~1.3.1]{FHR26}. Their proof in bounded degree reduces to highly regular elements by an argument with invariant random subgroups, and for that reason ``does not give an effective bound on the volume of the $R$-thin part''~\cite[p.~5]{FHR26}. Raimbault listed the same bound among future directions in 2022 and identified two obstacles: estimates for irregular elements and an arithmetic argument that is uniform as the degree of the trace field grows~\cite[p.~18]{Rai22}.

\subsection{The main result}
Throughout, $G$ is a connected adjoint semisimple Lie group without compact factors, realized as the identity component of the automorphism group of its Lie algebra~$\g$. Haar measure on $G$ is normalized so that the same complex volume form gives mass one to the adjoint group of a compact real form of $\g_\C$, as in~\cite[Section~2.3]{FHR26}, and $X=G/K$ carries a fixed $G$-invariant Riemannian metric with distance~$d$. We put
\[
M_{\le R}=\{\Gamma x\in M: d(x,\gamma x)\le 2R\text{ for some }\gamma\in\Gamma\setminus\{1\}\}.
\]
An \emph{irreducible congruence arithmetic lattice} is a lattice $\Gamma\subset G$ for which there exist a number field~$k$, an absolutely simple Lie algebra $\g_k$ over~$k$ such that $\g_k\otimes_\Q\R$ is the product of $\g$ and a compact Lie algebra, and a connected algebraic $k$-group $H$ with Lie algebra $\g_k$, given by a faithful $k$-rational representation, such that $\Gamma$ contains the image in $G$ of a principal congruence subgroup of $H(k)$. Precise definitions are in Section~\ref{sec:setting}.

\begin{theorem}\label{thm:main}
Let $G$, $K$, the normalized Haar measure and the invariant metric on $X$ be fixed. There are $\alpha,\beta,V_0>0$ such that every irreducible congruence arithmetic lattice $\Gamma\subset G$ whose quotient $M=\Gamma\backslash X$ has volume $V\ge V_0$ satisfies
\[
\vol(M_{\le\beta\log V})\le V^{1-\alpha}.
\]
\end{theorem}

The lattice may have torsion and may be uniform or nonuniform, and the degree $[k:\Q]$ is unrestricted. One pair $(\alpha,\beta)$ serves for all commensurability classes in~$G$.

\subsection{Relation to the conjecture}
Theorem~\ref{thm:main} is Conjecture~1.1 of~\cite{FHR26} with the following specifications.

\emph{Irreducibility.} The printed conjecture does not mention irreducibility. The hypothesis is needed: for products $\Gamma_1\times\Gamma_2$ with $\Gamma_1$ fixed, a positive proportion of the volume stays thin, as Raimbault observed~\cite[Section~1.1.2]{Rai17}. The authors of the conjecture state irreducibility in~\cite[Theorem~B, Lemmas~5.8 and~5.11]{FHR26} and in~\cite[Theorem~D]{FHR22}. We encode it by the absolute simplicity of~$\g_k$.

\emph{Threshold.} The inequality is asserted for $V\ge V_0$. Some threshold is implicit in the conjecture, since the inequality fails for $V\le 1$ whenever the thin part has positive volume.

\emph{Group and measure.} The group is connected, adjoint and without compact factors, as in~\cite[Section~3]{FHR26} and~\cite[Section~2.1]{FHR22}. The compact dual is taken in adjoint form, which changes volumes by a factor depending only on~$G$. Volumes are computed on a fundamental domain in~$G$; with $K$ given mass one they agree with volumes on $\Gamma\backslash X$.

\emph{Metric.} In~\cite[Section~2.4]{FHR26} the metric is scaled so that its volume agrees with the quotient measure. Here the constants are chosen after the metric, and the proof applies to every invariant metric. Appendix~\ref{app:lean} discusses a condition on the scale of the metric in the formal statement.

\emph{Thin part.} We use $d(x,\gamma x)\le 2R$, following the description by $B(2R)$ in~\cite[Section~2.4.2]{FHR26}. Another formula there has $R/2$. A fixed factor only rescales~$\beta$.

\emph{Congruence lattices.} The group $H$ may be any central cover defined by a faithful representation. This includes the adjoint group used in~\cite[Section~2.5]{FHR26} and the simply connected group used in~\cite[Section~5]{FHR26}. Commensurability of $\Gamma$ with the congruence subgroup follows from discreteness and is part of the proof (Section~\ref{sec:rat}).

\subsection{Earlier results}
A bound of the same shape was known inside one commensurability class. For congruence subgroups of a fixed cocompact arithmetic lattice $\Gamma_0$, Ab\'ert et al.\ proved $\vol(M_{<R})\le e^{cR}V^{1-\mu}$ with $c,\mu$ depending on~$\Gamma_0$~\cite[Theorem~1.12]{ABBGNRS}. Raimbault proved $\vol(M_{\le\varepsilon\log V})\le V^{1-\delta}$ for torsion-free congruence covers of a fixed Bianchi orbifold~\cite[Theorem~3.1 and Section~3.1.1]{Rai13}. Finis and Lapid approximated open subgroups of $p$-adic groups by congruence subgroups in order to study such towers~\cite[Theorems~2.2 and~3.1]{FL18}.

Across commensurability classes, Raimbault obtained a power saving at each fixed radius, without explicit dependence on the radius, for some families of lattices in $\mathrm{SL}_2(\C)$ with quadratic or cubic trace field and for related families~\cite[Theorems~A, C and~D]{Rai17}. For torsion-free congruence arithmetic lattices in $\mathrm{PGL}_2(\R)$ and $\mathrm{PGL}_2(\C)$, Fr\k{a}czyk showed that at radius $C+\eta[k:\Q]$ the thin part has volume $\ll V^{11/12}\Delta_k^{-4/9}$~\cite[Theorem~3]{Fra21}. The first version of the paper of Fr\k{a}czyk, Hurtado and Raimbault remarked that the conjecture was proved there for these two groups~\cite[Section~1.5.1]{FHR22a}; the later account corrects this and describes the result as a weaker version with $\log V$ replaced by the degree~\cite[Section~1.3.1]{FHR26}. For irreducible arithmetic lattices in every $G$ they proved $\vol(M_{\le\eta[k:\Q]})\le Ve^{-c[k:\Q]}$~\cite[Theorem~D]{FHR22}, and for fixed degree they bounded a partial trace over strongly regular elements~\cite[Theorem~5.6]{FHR26}.

Several related results give weaker rates or no rate. The reduction through invariant random subgroups of Fr\k{a}czyk and Raimbault gives qualitative convergence~\cite[Theorem~A, Proposition~2.4]{FR19}. Belolipetsky and Hurtado proved a height gap of order $\log V/[k:\Q]^2$ in products of groups $\mathrm{PGL}_2$ and deduced qualitative convergence~\cite[Theorems~1.1 and~6.1]{BH25}. Gekhtman, Machado, Solan and Yifrach obtained the rate $O((\log^*V)^{-1/8})$ at fixed radius for all lattices in a simple group of higher rank, and remarked that ``under number-theoretic assumptions'' one could expect ``a single logarithm of the covolume''~\cite[Theorem~1.2 and Section~1.2.2]{GMSY26}. For multiplicities, Fr\k{a}czyk, Harcos, Maga and Mili\'cevi\'c proved density bounds across families of quaternion lattices of bounded degree~\cite[Theorem~1]{FHMM24}.

\subsection{What is new and what was known}
To our knowledge, no proof of the power saving at a radius proportional to $\log V$, with one pair of constants for all commensurability classes and all degrees of the trace field in a given~$G$, was public before this one. The following parts of the method also appear to be new: an effective reduction to points at which short elements span a full algebra, obtained from a contracting random walk on Pl\"ucker vectors; an arithmetic bound $e^{C(R+[k:\Q])}V^{1-\alpha_0}$, uniform in degree and level, obtained by counting orbits of short spanning families in place of the trace formula; a graded bound for the number of cosets fixed by such a family in deep congruence levels; and a lower bound for the covolume obtained from one torus packet, with class numbers and regulators of Galois lattices compared through a balanced product of residues, or in dimension three from integral quaternions.

Many ingredients are known and are proved again in the form needed here. The growth of volumes under a uniform spectral gap comes from~\cite[Theorem~4.1 and Lemma~4.2]{FHR22}; we obtain the gap itself from a contracting walk, and a related uniform gap appears in~\cite[Section~4]{Ske26}. The bound in large degree is an analogue of~\cite[Theorem~D]{FHR22}, proved for congruence lattices through the almost laws of Thom~\cite[Corollary~1.2]{Tho13} and the height gap that Chen, Hurtado and Lee derive from them~\cite[Theorem~1.1, Section~3]{CHL25}. The character method for counting fixed cosets and the character bound are due to Fr\k{a}czyk~\cite[Sections~5.1 and~5.3]{Fra21}, and we use a weak form of the lower bounds of Landazuri and Seitz for character degrees~\cite[p.~419]{LS74}. Further classical inputs are the finiteness theorem of Borel and Harish-Chandra~\cite{BHC62}, Borel's density theorem~\cite{Bor60}, the argument of Ramanathan~\cite{Ram64} as given by Borel~\cite[Theorem~5]{Bor66}, self-adjoint coordinates after Mostow~\cite{Mos55} obtained by minimization after Kempf and Ness~\cite{KN79} and Lauret~\cite{Lau03}, positivity of the top Lyapunov exponent after Furstenberg~\cite{Fur63}, and strong approximation in the spirit of Nori~\cite{Nor87} and Platonov~\cite{Pla69}. The comparison of residues rests on the derivative determinant method developed in 2026 for Landau--Siegel zeros; the credits are given in Section~\ref{sec:res}.

An earlier unpublished written proof, from which the formalization started, kept the same three-part plan and used a different arithmetic argument. That argument followed the adelic setup and class count of~\cite[Sections~5 and~7]{FHR26} and the adelic trace strategy of~\cite[Sections~4--6]{Fra21}. It used the volume formula of Prasad~\cite[Theorem~3.7]{Pra89}, the bounds on volumes and indices of Borel and Prasad~\cite[Theorem~A, Sections~2 and~5]{BP89}, Margulis and Rohlfs~\cite[Proposition~2.6]{MR86} and Belolipetsky and Emery~\cite[Section~4]{BE12}, the torus volumes of Ullmo and Yafaev~\cite[Sections~2.1.3--2.1.4, Proposition~3.1]{UY15}, and Stark's analysis of exceptional zeros~\cite[Section~2]{Sta74}; compare~\cite[Theorem~1.1]{CLZ25}. The present proof uses none of these results, apart from the normalization of Haar measure that~\cite[Section~2.3]{FHR26} takes from~\cite{Pra89}.

\subsection{Limits}
Theorem~\ref{thm:main} concerns irreducible congruence arithmetic lattices in one fixed group~$G$. The constants $\alpha$, $\beta$ and $V_0$ are not computed, and the values of $\alpha$ and $\beta$ that the proof gives are small.

We do not derive consequences for multiplicities or Betti numbers. Standard arguments of this kind, going back to the limit formula of DeGeorge and Wallach~\cite{DW78} and its extension to cusp forms by Savin~\cite[Main Theorem]{Sav89}, are carried out in~\cite[Section~8.3]{FHR26},~\cite[Section~10.2]{Fra21} and~\cite[Section~6.10]{ABBGNRS} for cocompact lattices, using the trace inequality of~\cite[Section~3.2]{DW78}, which we know through~\cite[Section~10.2]{Fra21} and~\cite[Section~6.10]{ABBGNRS}, and asymptotics of matrix coefficients such as those of Knop, Kr\"otz and Schlichtkrull~\cite[(6.12)--(6.22)]{KKS17}. Raimbault notes the bounds on Betti numbers outside the middle degree that such an estimate is expected to give~\cite[p.~18]{Rai22}. Beyond congruence lattices, an extension would require control of the congruence kernel; when the Margulis--Platonov conjecture holds, a central congruence kernel is dual to the metaplectic kernel and so has order polynomial in the degree~\cite[Theorems~2(1) and~3]{PR10}.

\subsection{Outline of the proof}
Let $d=[k:\Q]$, let $\delta=\abs{\disc k}$, let $D=\dim_k\g_k$, and write $\E{C}=\exp(C(R+d))$. Inside the proof all distances are measured by an operator length on~$G$, which is controlled by the Riemannian distance (Section~\ref{sec:setting}).

\emph{Rationality} (Section~\ref{sec:rat}). The lattice $\Gamma$ acts on $\g_k$ by $k$-automorphisms with integral traces, spans $\Mat_D(k)$ and preserves a lattice.

\emph{Effective reduction} (Section~\ref{sec:gap}). Call a point $x$ good at radius $R$ if the elements of $\Gamma$ moving $x$ by at most $R$ generate the same real algebra as all of $\Gamma$ in a fixed tensor power of the adjoint representation and its dual. We prove
\[
\vol(\thin{R})\le\vol(\good{q}{C(R+L)})+Ce^{-cL}V,
\]
where $\thin{R}$ is the thin set and $\good{q}{\cdot}$ the good set. The idea is to watch the algebra generated by short elements at a bounded number of increasing scales. At a thin point that is not good, this algebra is proper and stabilizes at some scale. The regions attached to distinct stabilized algebras have disjoint neighborhoods, and each such region expands exponentially because of a uniform spectral gap on the quotient of $G$ by the stabilizer of the algebra. The gap comes from a finite random walk that contracts a small negative moment of the norm of Pl\"ucker vectors.

\emph{Large degree} (Section~\ref{sec:deg}). Either $d$ is bounded or $\vol(\thin{\eta d})\le Ce^{-cd}V$. At a good point one evaluates an almost law for the unitary group on short elements. The resulting defect is an algebraic integer, small at the compact places, and the product formula bounds $d$ linearly in the radius.

\emph{The arithmetic bound} (Section~\ref{sec:orb}). For some fixed $q$ we prove $\vol(\good{q}{R})\le\E{C}V^{1-\alpha_0}$. At each good point there is a short family of elements of $\Gamma$ that spans $\Mat_D(k)$ and determines the Lie bracket. Such a family pins down a region of volume at most $\E{C}$, and there are at most $\E{C}$ orbits of such families under the normalizer $\Delta$ of the order $\Ok[\Gamma]$. It remains to bound the number $m$ of $\Gamma$-orbits inside one $\Delta$-orbit. With $J=[\Delta:\Gamma]$ we show $m\le\E{C}\delta^{\varepsilon}J^{1-a}$ and $J\delta^{\beta}\le\E{C}V$, and interpolate.

\emph{The level bound} (Sections~\ref{sec:cover} and~\ref{sec:level}). In an explicit model of the simply connected cover, the number of cosets fixed by a short family is estimated prime by prime. In deep congruence levels a graded argument bounds it by a power of the residue cardinality determined by the valuation of a Laplacian determinant. On the top layer at good primes, Fr\k{a}czyk's character bound gives the saving.

\emph{The covolume bound} (Sections~\ref{sec:quat}--\ref{sec:res}). When $D=3$ we compare the number of integral quaternions of a given norm with the number of collisions of the points they produce. When $D>3$ we spread out the packet of one anisotropic torus. The number of separated points in the packet is governed by class numbers and regulators of Galois lattices, which we compare through Artin induction and a bound on balanced products of residues of Dedekind zeta functions.

\emph{Combination} (Section~\ref{sec:setting}). If $\log V$ is small compared with $d$, the bound in large degree applies. Otherwise $e^{Cd}$ is a small power of $V$, and the reduction with $R=L=\beta\log V$ gives the theorem.

The formal proof has about 156,000 lines. We give the ideas and the nonstandard arguments, and we indicate where routine verifications can be found in the Lean code~\cite{Repo}, naming modules by their paths inside the directory \lean{ThinPart}. Every step used in the proof of Theorem~\ref{thm:main} is proved in Lean, and no result from the literature is assumed. Numbering of cited results follows the arXiv versions listed in the bibliography.

\section{Setting and deduction of the main theorem}\label{sec:setting}

\subsection{Definitions}

\begin{definition}[The group and its measure]\label{def:group}
Let $\g$ be a nonzero real Lie algebra whose Killing form is nondegenerate and which has no nonzero ideal on which the Killing form is negative definite. Let $G\subset\GL(\g)$ be the identity component of $\Aut(\g)$, and let $K$ be a maximal compact subgroup of~$G$. The Haar measure $\mu$ on $G$ is \emph{normalized} if there are a compact real form $\g'$ of $\g_\C$ and an isomorphism $P\colon\g'_\C\to\g_\C$ such that $\mu$ and the Haar probability measure on the identity component of $\Aut(\g')$ are defined by the same complex volume form, transported by~$P$.
\end{definition}

\begin{definition}[Metric and thin part]\label{def:thin}
An invariant Riemannian metric on $X=G/K$ is given by a $K$-invariant positive semidefinite symmetric form $Q$ on $\g$ with kernel the Lie algebra $\kk$ of~$K$. The distance $d(gK,hK)$ is the infimum of $\int_0^1 Q(v(t),v(t))^{1/2}\,dt$ over $C^1$ curves $\gamma$ in $G$ from $g$ to $hK$ with $\gamma'=\gamma\cdot\ad v$. For a subgroup $\Gamma\subset G$, the preimage in $G$ of the thin part $M_{\le R}$ is the set of $g$ with $d(gK,\gamma gK)\le 2R$ for some $\gamma\in\Gamma\setminus\{1\}$. The volume of a left $\Gamma$-invariant set is the $\mu$-measure of its intersection with a fundamental domain of~$\Gamma$.
\end{definition}

\begin{definition}[Irreducible congruence arithmetic lattices]\label{def:cong}
A discrete subgroup $\Gamma\subset G$ of finite covolume is an \emph{irreducible congruence arithmetic lattice} if there exist
\begin{enumerate}
\item a number field $k$ and a nonzero Lie algebra $\g_k$ over $k$ of dimension $D$ whose Killing form is nondegenerate and whose scalar extension to an algebraic closure $\bar k$ has no ideals other than $0$ and itself;
\item homomorphisms of Lie algebras from $\g_k$ to $\g$ and to a semisimple Lie algebra $\g'$ with negative definite Killing form whose joint image spans $\g\times\g'$ over $\R$, with $\dim\g+\dim\g'=D[k:\Q]$;
\item a faithful $k$-linear representation $\rho\colon\g_k\to\Mat_m(k)$ and an integer $N\ge 1$,
\end{enumerate}
with the following property. Let $H(\bar k)\subset\GL_m(\bar k)$ be the subgroup generated by $\exp\rho(x)$ for all $x\in\g_{\bar k}$ with $\rho(x)$ nilpotent. Whenever $h\in\Mat_m(k)$ lies in $H(\bar k)$, has $h-1\in N\Mat_m(\Ok)$, and acts on $\g_k$ by a matrix $a$ (that is, $h\rho(x)=\rho(ax)h$), every element of $G$ inducing $a$ on the image of $\g_k$ belongs to~$\Gamma$.
\end{definition}

For a semisimple Lie algebra in characteristic zero, the group generated by the exponentials of nilpotent elements is the group of $\bar k$-points of the connected algebraic subgroup with that Lie algebra, and the principal congruence subgroups form a basis of the congruence topology. These identifications with the usual language are background; the formal theorem concerns Definition~\ref{def:cong}.

\subsection{Operator length}
Fix a basis of~$\g$. For $g\in G$ let $\ell(g)=\log\max(1,\norm g,\norm{g^{-1}})$, where $\norm\cdot$ is the operator norm for the supremum norm. Put $\operatorname{dist}(x,y)=\ell(x^{-1}y)$ and write $\operatorname{disp}(g,x)=\operatorname{dist}(x,gx)$. For a lattice $\Gamma$ let
\[
\Gamma_R(x)=\{\gamma\in\Gamma:\operatorname{disp}(\gamma,x)\le R\},\qquad \thin{R}=\{x\in G:\Gamma_R(x)\ne\{1\}\}.
\]
From now on $\vol(Y)$ denotes the volume of the image of a $\Gamma$-invariant set $Y\subset G$ in $\Gamma\backslash G$, and $V=\vol(G)$.

\begin{lemma}\label{lem:oplen}
There is $C>0$, depending only on $G$, $K$ and the metric, such that for every $R\ge 0$ the preimage of $M_{\le R}$ lies in $\thin{C(R+1)}$. Moreover, balls of radius $r$ for $\operatorname{dist}$ have measure at most $e^{C(r+1)}$.
\end{lemma}

\begin{proof}
Choose a $K$-invariant inner product on~$\g$. For $v\in\kk$ the operator $\ad v$ is skew, so the symmetric part of $\ad v$ is controlled by $Q(v,v)^{1/2}$. Along a curve, Gr\"onwall's inequality bounds the growth of the inner product of $\gamma(t)^{-1}u$ exponentially in the length. Comparing norms gives $\ell(g^{-1}h)\le C(r+1)$ when $d(gK,hK)\le r$. Exponential growth of balls follows by covering with translates of a fixed neighborhood through a finite code on the entries. The details are in \lean{OrbitGeom/InvForm}, \lean{PathBound}, \lean{BallVol} and \lean{OpLen}.
\end{proof}

\subsection{The four inputs}
For a lattice as in Definition~\ref{def:cong} we write $d=[k:\Q]$ and $\delta=\abs{\disc k}$, and for a radius $R\ge 0$ we put $\E{C}=\exp(C(R+d))$. Constants denoted $C$ depend only on $G$, $K$, $\mu$ and the metric, and may change from line to line. Since $D\le\dim\g$, quantities depending only on $D$ are bounded in terms of~$G$. 

\begin{proposition}[Rationality]\label{prop:rat}
Every irreducible congruence arithmetic lattice $\Gamma$ admits a homomorphism $\sigma\colon\Gamma\to\GL(\g_k)$ such that each $\sigma(\gamma)$ is a $k$-automorphism of $\g_k$ inducing $\gamma$ on~$\g$ and has integral trace, the image of $\sigma$ spans $\operatorname{End}_k(\g_k)$ over~$k$, and the image preserves a full $\Ok$-lattice in~$\g_k$.
\end{proposition}

We identify $\gamma$ with $\sigma(\gamma)$ and write $\Ok[\Gamma]\subset\Mat_D(k)$ for the $\Ok$-span of the image.

Let $\tau_q$ be the $q$-th tensor power of the real representation $\R\oplus\g\oplus\g^*$ of~$G$. The matrix coefficients of $\tau_q$ are the polynomials of degree at most $q$ in the entries of $g$ and~$g^{-1}$. For a subset $S\subset\Gamma$ the \emph{envelope} $\operatorname{env}_q(S)$ is the real span of $\tau_q$ on the monoid generated by~$S$.

\begin{definition}[Good points]\label{def:good}
For $q\ge 0$ and $R\ge 0$, the good set $\good{q}{R}$ consists of the points $x\in G$ with $\operatorname{env}_q(\Gamma_R(x))=\operatorname{env}_q(\Gamma)$.
\end{definition}

\begin{proposition}[Effective reduction]\label{prop:red}
For each $q$ there are $C,c>0$ such that for every $\Gamma$ as above, $R\ge 0$ and $L\ge 1$,
\[
\vol(\thin{R})\le\vol(\good{q}{C(R+L)})+Ce^{-cL}V.
\]
\end{proposition}

\begin{proposition}[Large degree]\label{prop:deg}
There are $\eta,c>0$, $C\ge 0$ and $D_0$ such that for every $\Gamma$ as above either $d\le D_0$ or $\vol(\thin{\eta d})\le Ce^{-cd}V$.
\end{proposition}

\begin{proposition}[Arithmetic bound]\label{prop:arith}
There are $q$, $C\ge 0$ and $\alpha_0>0$ such that for every $\Gamma$ as above and $R\ge 0$,
\[
\vol(\good{q}{R})\le\E{C}\,V^{1-\alpha_0}.
\]
\end{proposition}

\subsection{Deduction}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Propositions~\ref{prop:rat}--\ref{prop:arith}]
Let $q,C_1,\alpha_0$ come from Proposition~\ref{prop:arith}, $C_2,c_2$ from Proposition~\ref{prop:red} for this~$q$, and $\eta,c_3,C_3,D_0$ from Proposition~\ref{prop:deg}, with $D_0$ replaced by $\max(D_0,0)$. Put $A_1=C_1+1$, $A_2=C_2+1$, $\kappa=4A_1/\alpha_0$,
\[
\beta=\min\Bigl(\frac{\eta}{\kappa},\frac{\alpha_0}{8A_1A_2}\Bigr),\qquad \gamma=\min\Bigl(\frac{\alpha_0}{2},\,c_2\beta,\,\frac{c_3}{\kappa}\Bigr),
\]
and $B=e^{C_1D_0}+C_2+C_3$. We claim that $\vol(\thin{\beta\log V})\le BV^{1-\gamma}$ whenever $\beta\log V\ge 1$.

If $d>D_0$ and $\log V<\kappa d$, then $\beta\log V\le\eta d$ and $c_3d\ge (c_3/\kappa)\log V$, so Proposition~\ref{prop:deg} gives the claim. Otherwise $C_1d\le C_1D_0+(\alpha_0/4)\log V$. Apply Proposition~\ref{prop:red} with $R=L=\beta\log V$. Since $2C_1C_2\beta\le\alpha_0/4$, the first term is at most $e^{C_1D_0}V^{1-\alpha_0/2}$, and the second is at most $C_2V^{1-c_2\beta}$.

Taking $V_0$ large enough that $BV^{1-\gamma}\le V^{1-\gamma/2}$ gives the bound for the operator length with exponent $\alpha=\gamma/2$. Lemma~\ref{lem:oplen} transfers it to the Riemannian thin part after dividing $\beta$ by a constant and enlarging~$V_0$.
\end{proof}

\section{A uniform spectral gap and the effective reduction}\label{sec:gap}

\subsection{Self-adjoint coordinates}

\begin{lemma}\label{lem:selfadj}
There is a basis of $\g$ in which the transpose of every inner derivation is an inner derivation.
\end{lemma}

\begin{proof}
This goes back to Mostow~\cite{Mos55}. We obtain it by the variational method of Kempf and Ness~\cite{KN79} and Lauret~\cite{Lau03}. Consider the set of structure constants isomorphic to those of $\g$ with the same determinant of the Killing form. A limit of such brackets is again a Lie bracket with nondegenerate Killing form, and it is isomorphic to $\g$ by local rigidity: for a perturbation $\varphi$ of a semisimple bracket, the Casimir homotopy $(h\varphi)(y)=\sum_i[e_i,\varphi(f_i,y)]$, with $(f_i)$ the Killing-dual basis, makes $\varphi$ differ from the coboundary of $h\varphi$ by a term quadratic in $\varphi$. The inverse function theorem moves a nearby bracket to a slice transverse to the coboundaries, where the remaining perturbation equals a quadratic expression in itself and therefore vanishes. Thus the set is closed, and the squared Euclidean norm of the structure constants attains a minimum. At a minimum the first variation along every commutator direction vanishes. If $A$ is a derivation, testing with the direction $[A,A^{\top}]$ shows that $A^{\top}$ is a derivation, and every derivation is inner. See \lean{GapTheory/Casimir}, \lean{Homotopy}, \lean{LocalSolve}, \lean{Rigidity}, \lean{BrAct} and \lean{MinBracket}.
\end{proof}

In these coordinates write $\ad\g=\kk\oplus\mathfrak{p}$ for the skew-symmetric and symmetric parts. Since $\g$ has no compact ideal, $\kk=[\mathfrak{p},\mathfrak{p}]$ and $\mathfrak{p}=[[\mathfrak{p},\mathfrak{p}],\mathfrak{p}]$. We call a finite family $(A_i)$ of symmetric matrices in the image of the differential of a representation $\rho$ of $G$ a \emph{Cartan family} if each $A_i$ is a combination of triple brackets $[[A_a,A_b],A_c]$, the exponentials $\exp(tA_i)$ come from $G$, and conjugation by $\rho(G)$ preserves the span of the $A_i$ and their brackets. A basis of $\mathfrak{p}$ is a Cartan family for the adjoint representation, and Cartan families pass to tensor powers, duals, direct sums, and left multiplication and conjugation on matrices (\lean{GapTheory/SelfAdj}, \lean{Transport}).

\subsection{The contracting walk}

\begin{lemma}\label{lem:drift}
Let $S_i,T_i$ be finitely many pairs of real matrices with $\langle S_iu,T_iu\rangle=\norm u^2$, and let $U$ be a subspace such that for every $u\in U\setminus\{0\}$ some pair $S_iu,T_iu$ is not parallel. Then there are $s>0$ and $\lambda<1$ such that for all $u\in U\setminus\{0\}$
\[
\frac{1}{2N}\sum_{i=1}^N\Bigl[\Bigl(\frac{\norm{S_iu}^2}{\norm u^2}\Bigr)^{-s}+\Bigl(\frac{\norm{T_iu}^2}{\norm u^2}\Bigr)^{-s}\Bigr]\le\lambda .
\]
\end{lemma}

\begin{proof}
Take $\norm u=1$ and put $a_i=\log\norm{S_iu}^2$, $b_i=\log\norm{T_iu}^2$. By Cauchy--Schwarz $a_i+b_i\ge 0$, with strict inequality for some~$i$. By compactness of the unit sphere of $U$, $\sum_i(a_i+b_i)\ge c>0$ and $\abs{a_i}+\abs{b_i}\le M$ uniformly. For small $s$ we have $e^{-sz}\le 1-sz+s^2M^2$ when $\abs z\le M$, so the sum is at most $2N-sc+2Ns^2M^2$. This is an elementary form of Furstenberg's positivity of the top Lyapunov exponent~\cite{Fur63}.
\end{proof}

\begin{lemma}\label{lem:walk}
Let $(A_i)$ be a Cartan family for a representation $\rho$ of $G$ on $\R^n$. There are a finite symmetric family $(g_\omega)_{\omega\in\Omega}$ of elements of $G$, a constant $\lambda<1$, and for each subspace $W\subset\R^n$ a positive function $c_W$ on $G\times G$ such that $c_W(y,x)=c_W(x,y)^{-1}$, $c_{\rho(g)W}(gx,gy)=c_W(x,y)$, and
\[
\frac1{\abs\Omega}\sum_{\omega}c_W(x,xg_\omega)\le\lambda
\]
for all $x\in G$ whenever some $A_i$ does not preserve~$W$.
\end{lemma}

\begin{proof}
For a Cartan family the space splits orthogonally into the common kernel and the \emph{moving part}, the sum of the ranges of the~$A_i$. A common eigenvector of the $A_i$ is killed by all brackets and hence by all $A_i$. Consequently, for each nonzero $u$ in the moving part some $\exp(tA_i)u$ and $\exp(-tA_i)u$ are not parallel, and by compactness finitely many pairs $(i,t)$ suffice for all~$u$.

For a subspace $W$ of dimension $j$ let $w_W$ be the moving part of its Pl\"ucker vector in $(\R^n)^{\otimes j}$. It is nonzero when some $A_i$ does not preserve $W$, it is well defined up to a scalar, and it transforms equivariantly. Put
\[
c_W(x,y)=\Bigl(\frac{\norm{\rho(y)^{-1}w_W}^2}{\norm{\rho(x)^{-1}w_W}^2}\Bigr)^{-s_j}.
\]
Take the union over $j\le n$ of the finite sets of pairs found for the $j$-th tensor power, together with their inverses and the identity. For each $j$, Lemma~\ref{lem:drift} applied to this union gives $s_j$ and a contraction factor, since $\rho(xg)^{-1}w=\rho(g)^{-1}\rho(x)^{-1}w$.
\end{proof}

\begin{lemma}[Borel density]\label{lem:density}
Let $\Gamma\subset G$ be a lattice and $H\subset\Gamma$ a subgroup of finite index. The real span of $H$ in $\operatorname{End}(\g)$ contains~$\ad\g$.
\end{lemma}

\begin{proof}
Haar measure is right invariant because $G$ has a lattice. If a subspace $W$ is preserved by a subgroup $H$ of finite covolume and moved by the Cartan family, then $x\mapsto c_W(x,xg)$ is left $H$-invariant. By symmetry of the walk and right invariance, the integral over $H\backslash G$ of $c_W(x,xg)+c_W(x,xg^{-1})$ is at least twice the covolume, since $t+t^{-1}\ge 2$. This contradicts Lemma~\ref{lem:walk}. Apply this to the real span of $H$ under left multiplication: it is stable under left multiplication by $\ad\g$ and contains~$1$. The same argument shows that for every representation $\tau$ derived from the adjoint one, the real algebra spanned by $\tau(\Gamma)$ contains the differential of $\tau$ and hence $\tau(G)$. Compare~\cite{Bor60}.
\end{proof}

\subsection{From contraction to expansion}
Let a lattice $\Gamma$ act on a set $Z$ of labels. For an equivariant family of functions $f_z\ge 0$ on $G$ put $\operatorname{mass}(f)=\int_{\Gamma\backslash G}\sum_z f_z$. This is the sum over orbits of the integrals over $\Gamma_z\backslash G$.

\begin{proposition}[Uniform gap]\label{prop:gap}
Fix a representation with a Cartan family. There are $r\ge 0$ and $\eta>0$ with the following property. Let $\Gamma$ be a lattice acting on a set $Z$ of labels, mapped equivariantly to subspaces, and let $P\subset Z$ be a countable set of labels whose subspaces are moved by the family. There is an averaging operator $\mathcal A$, supported in distance $r$ and not decreasing the mass of equivariant families of indicators, such that for every equivariant family of measurable sets $(Y_z)$ supported on $P$ and of finite mass,
\[
\operatorname{mass}\bigl((\mathcal A\mathbf 1_{Y_z})^2\bigr)\le e^{-\eta}\operatorname{mass}(\mathbf 1_{Y_z}).
\]
\end{proposition}

\begin{proof}
Let $\mathcal Af(x)=\abs\Omega^{-1}\sum_\omega f(xg_\omega)$ for the walk of Lemma~\ref{lem:walk}. By Cauchy--Schwarz,
\[
(\mathcal Af(x))^2\le\Bigl(\tfrac1{\abs\Omega}\sum_\omega c_W(x,xg_\omega)\Bigr)\Bigl(\tfrac1{\abs\Omega}\sum_\omega c_W(xg_\omega,x)f(xg_\omega)^2\Bigr).
\]
The first factor is at most~$\lambda$. Integrating the second and using the symmetry of the walk gives again at most $\lambda$ times the mass of~$f^2$. So the squared norm contracts by~$\lambda^2$.
\end{proof}

\begin{lemma}[Expansion]\label{lem:expand}
In the situation of Proposition~\ref{prop:gap}, let $t>r$ and $L>0$. If the open $L$-neighborhoods $N_L(Y_z)$ of an equivariant family of measurable sets supported on $P$ are pairwise disjoint, then $\vol(\bigcup_zY_z)\le e^{-\eta\lfloor L/t\rfloor}V$.
\end{lemma}

\begin{proof}
As in~\cite[Theorem~4.1 and Lemma~4.2]{FHR22}, the average of the indicator of a set $Y$ of mass $a$ is supported in its $t$-neighborhood, of mass~$b$, so $a^2\le e^{-\eta}ab$ by Cauchy--Schwarz. Iterate over successive thickenings.
\end{proof}

\subsection{The reduction}

\begin{lemma}\label{lem:env}
Let $S\subset\Gamma$ be a finite symmetric set containing $1$ and some other element. If $W=\operatorname{env}_q(S)\ne\operatorname{env}_q(\Gamma)$, then some member of the Cartan family, acting by conjugation, does not preserve~$W$.
\end{lemma}

\begin{proof}
Suppose $W$ is stable under brackets with $d\tau_q(\g)$. Then $I=\{X\in\g:d\tau_q(X)\in W\}$ is an ideal of $\g$ containing $gX-X$ for $g\in S$, because $d\tau_q(gX-X)=-[d\tau_q(X),\tau_q(g)]\,\tau_q(g)^{-1}$. A nontrivial rational automorphism acts nontrivially on each simple factor of~$\g$, so $I=\g$. Then $W$ contains the algebra generated by $d\tau_q(\g)$, which contains $\tau_q(G)$, a contradiction.
\end{proof}

\begin{lemma}[Abstract reduction]\label{lem:absred}
Let $\Gamma$ act isometrically on a space with a pseudometric, with finite sets $\Gamma_R(x)$, and let $\nu$ be a measure. Suppose each subset of $\Gamma$ is assigned, monotonically and equivariantly, an element of a partially ordered set with maximum $\top$ in which every element other than $\top$ has rank less than~$J_0$. Assume that every equivariant family of measurable sets $(Y_z)$, indexed by proper envelopes of finite symmetric sets containing $1$ and another element and having pairwise disjoint $L$-neighborhoods, satisfies $\nu(\bigcup Y_z)\le\theta\,\nu(\text{all})$. Then for $R,L\ge 0$
\[
\nu(\thin{R})\le\nu\{x:\operatorname{env}(\Gamma_{R+4J_0L}(x))=\top\}+J_0\theta\,\nu(\text{all}).
\]
\end{lemma}

\begin{proof}
Put $R_j=R+4jL$. If $x\in\thin{R}$ and the envelope at scale $R_{J_0}$ is proper, the nondecreasing chain of envelopes at scales $R_0,\dots,R_{J_0}$ cannot strictly increase $J_0$ times. So $x$ lies in some stable set $Y_{j,z}$ of thin points whose envelopes at scales $R_j$ and $R_{j+1}$ both equal~$z$. If $x\in Y_{j,z}$ and $y\in Y_{j,z'}$ are within distance $2L$, then $\Gamma_{R_j}(x)\subset\Gamma_{R_{j+1}}(y)$ and conversely, whence $z=z'$. Thus for fixed $j$ the $L$-neighborhoods of the $Y_{j,z}$ are disjoint, and the claim follows by summing over~$j$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:red}]
Apply Lemma~\ref{lem:absred} to the envelopes $\operatorname{env}_q$, ranked by dimension, with $J_0$ the dimension of the ambient matrix algebra. Lemmas~\ref{lem:env} and~\ref{lem:expand} and Proposition~\ref{prop:gap} give $\theta\le Ce^{-cL}$. The bookkeeping is in \lean{GapTheory/FullReduction} and \lean{WordBridge}.
\end{proof}

\begin{lemma}[Escape]\label{lem:escape}
For each $q$ there is $n_q$ with the following property. Let $f$ be a real function on finite tuples in $G$ which, in each variable separately, is a linear function of $\tau_q$, and which does not vanish identically. If $x\in\good{q}{R}$ and $R\ge 0$, there is a tuple of elements of $\Gamma_{n_qR}(x)$ at which $f$ is nonzero.
\end{lemma}

\begin{proof}
An envelope of dimension at most $n_q$ is spanned by products of $n_q$ generators, and $\operatorname{env}_q(\Gamma)$ contains $\tau_q(G)$ by the proof of Lemma~\ref{lem:density}. Replace the variables one at a time. The same holds for polynomial functions of bounded degree (\lean{GapTheory/PolyFun}, \lean{WordEscape}).
\end{proof}

Because envelopes are taken over~$\R$, Lemma~\ref{lem:escape} applies to functions mixing several archimedean places of~$k$, such as norms to~$\Q$. Fullness over $\R$ also implies fullness of the corresponding envelope over~$k$.

\section{Commensurability and rationality}\label{sec:rat}

Fix a lattice $\Gamma$ with data as in Definition~\ref{def:cong}. Let $\Gamma_0\subset\Gamma$ be the image in $G$ of the principal congruence subgroup of level $N$, and let $\Lambda=\{x\in\g_k:\rho(x)\in\Mat_m(\Ok)\}$, a full $\Ok$-lattice closed under the bracket.

\begin{lemma}\label{lem:bhc}
The stabilizer in $\Aut(\g\times\g')$ of a full $\Z$-lattice in $\g\times\g'$ closed under the bracket has finite covolume, in the following packing form: for every nonempty open set $U$ and every $r$, there is a bound on the number of translates $U a_i$ such that for each point $x$ there are at most $r$ pairs $(i,s)$, with $s$ in the stabilizer, satisfying $xsa_i^{-1}\in U$.
\end{lemma}

\begin{proof}
This is the finiteness theorem of Borel and Harish-Chandra~\cite{BHC62}. The formal proof is in the folder \lean{BorelHarishChandra}, whose origin is recorded in Appendix~\ref{app:lean}, and is connected to our definitions in \lean{LieArith/OrderLat}.
\end{proof}

\begin{lemma}\label{lem:index}
The image of the principal congruence subgroup of level $N$ has finite index in the group of $k$-automorphisms of $\g_k$ preserving~$\Lambda$.
\end{lemma}

\begin{proof}
Over $\bar k$ the image of $H(\bar k)$ has finite index in $\Aut(\g_{\bar k})$: Cartan subalgebras are conjugate, an automorphism fixing a Cartan subalgebra pointwise acts on each root space by a scalar and is a product of elements of the tori of $\mathfrak{sl}_2$-triples, and the normalizer of a Cartan subalgebra acts on the finite root system (\lean{LieArith/Inner}, \lean{LieBridge}).

Let $u\in H(\bar k)$ lift an automorphism preserving~$\Lambda$. The algebra generated by $\rho(\g_k)$ is semisimple, $u$ lies in it, and $u$ has determinant one on each irreducible summand. Conjugation by $u$ maps the integral envelope of $\rho(\Lambda)$ into itself. On an irreducible summand of dimension $r$ over a number field $E\supset k$, conjugating matrix units shows that all products $u_{ab}(u^{-1})_{ce}$ lie in $E$ and have bounded denominators. Since $\det u=1$, the $r$-th power of each entry lies in $E$ with valuations divisible by $r$ outside a fixed finite set of primes. There are finitely many such Kummer classes, so all entries of all lifts lie in one fixed finite extension of $k$ and have bounded denominators (\lean{LieArith/Kummer}, \lean{Ctrl}).

For $\tau\in\Gal(\bar k/k)$ the element $\tau(u)u^{-1}$ lies in the finite kernel of $H(\bar k)\to\Aut(\g_{\bar k})$. There are finitely many possibilities for the cocycle $\tau\mapsto\tau(u)u^{-1}$, and two lifts with the same cocycle differ by an element defined over~$k$. Finally, invertible matrices over $k$ with bounded denominators for themselves and their inverses fall into finitely many classes modulo the congruence subgroup of level $N$ (\lean{LieArith/Descent}, \lean{IsoIndex}).
\end{proof}

\begin{lemma}\label{lem:commens}
The subgroup $\Gamma_0$ has finite index in~$\Gamma$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:bhc} to the image of $\Lambda$ in $\g\times\g'$. Inside the open subgroup of $k$-linear automorphisms lying over~$G$, the stabilizer consists of rational automorphisms, projects injectively to~$G$, and by Lemma~\ref{lem:index} is covered by finitely many cosets of the preimage of~$\Gamma_0$. If $\Gamma_0$ had infinite index in the discrete group~$\Gamma$, lifts of infinitely many coset representatives would violate the packing property (\lean{LieArith/Packing}, \lean{Commens}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rat}]
If a monoid in $\Mat_D(k)$ has a real span in $\operatorname{End}(\g)$ containing $\ad\g$, then its $k$-span is a subalgebra containing $\ad\g_k$, hence all of $\Mat_D(k)$ by absolute simplicity. By Lemma~\ref{lem:density} this applies to every subgroup of finite index in~$\Gamma_0$.

Every element of $G$ commutes with the action of $k$ on~$\g$, because a generator of $k$ acts as a simple root of its minimal polynomial and such roots are isolated among commuting matrices. Let $\gamma\in\Gamma$. The elements of $\Gamma_0\cap\gamma^{-1}\Gamma_0\gamma$ span $\Mat_D(k)$, so conjugation by $\gamma$ is induced by a $k$-linear automorphism of $\Mat_D(k)$ preserving $\ad\g_k$, and $\gamma$ comes from a $k$-automorphism $\sigma(\gamma)$ (\lean{LieArith/Rational}).

A positive power of each $\sigma(\gamma)$ preserves $\Lambda$, so $\tr\sigma(\gamma)\in\Ok$. For a basis $(b_i)$ of $\Mat_D(k)$ inside $\sigma(\Gamma)$, the determinant of the Gram matrix $(\tr b_ib_j)$ multiplies $\Ok[\Gamma]$ into the span of the~$b_i$. Thus $\Ok[\Gamma]$ is finitely generated and $\sigma(\Gamma)$ preserves a lattice. This is the argument of Ramanathan~\cite{Ram64} as given by Borel~\cite[Theorem~5]{Bor66}; see \lean{LieArith/Overgroup} and \lean{OvergroupReal}.
\end{proof}

\section{The bound in large degree}\label{sec:deg}

\begin{lemma}\label{lem:places}
There are $C,s\ge 0$ such that for every $\Gamma$ there is a set $S$ of at most $s$ embeddings $k\to\C$ with the following properties. For $e\notin S$ there is a fixed change of basis making $e(a)$ unitary for every $k$-automorphism $a$ of $\g_k$ realized by some $g\in G$. For every embedding $e$ and every $x\in G$, $\abs{e(\tr a)}\le\exp(C+C\operatorname{disp}(g,x))$.
\end{lemma}

\begin{proof}
Let $S$ consist of the embeddings occurring in $\g_\C$; their number is at most $\dim\g$. At the other embeddings the Killing form of the compact complement $\g'$ gives a positive definite Hermitian form invariant under all automorphisms. At embeddings in $S$ the trace is read off from a block of $x^{-1}gx$ (\lean{OrbitGeom/PlacesC}).
\end{proof}

Write $[x,y]=xyx^{-1}y^{-1}$ and $y^c=cyc^{-1}$. A \emph{commutator tree} is a word in one variable $a$ and finitely many distinct conjugating variables $c_i$, built from leaves $[a^m,(a^m)^{c_i}]$ with $m\ge 1$ by the operations $(w,w')\mapsto[w,(w')^{c_i}]$ and $w\mapsto[w,w^{c_i}]$. For a tree $w$ and a tuple $v=(a,u,(c_i))$ the \emph{defect} is $\operatorname{def}_w(v)=\tr(w(v)u)-\tr u$.

\begin{lemma}[Almost law]\label{lem:law}
For each $n$ and $\varepsilon>0$ there is a commutator tree $w$ with distinct conjugating variables such that $\abs{\operatorname{def}_w(v)}\le\varepsilon$ for all tuples $v$ in the unitary group $U(n)$.
\end{lemma}

\begin{proof}
We follow Thom~\cite{Tho13}. The length $\ell_U(g)=\norm{g-1}$ in the operator norm is conjugation invariant and satisfies $\ell_U([g,h])\le 2\ell_U(g)\ell_U(h)$ and $\ell_U([g,h])\le 2\min(\ell_U(g),\ell_U(h))$. By compactness and the pigeonhole principle there is $h$ such that every $a\in U(n)$ has $\ell_U(a^m)\le 1/8$ for some $1\le m\le 2^h$. Take the leaves for $m=1,\dots,2^h$, apply the squaring operation $h$ times to each, join them in a full binary tree, and apply $j$ further squaring steps. The leaf with $\ell_U(a^m)\le 1/8$ has length at most $1/4$, each squaring step at least halves a length below $1/4$, and each node at most doubles the smaller length. The result has length at most $2^{-j}$.
\end{proof}

Fix for each $n$ such a tree $w_n$ with $\varepsilon=1/2$, and let $q_n$ exceed its word length by one.

\begin{lemma}[Height gap]\label{lem:height}
There is $C_1\ge 0$ such that if $v$ is a tuple of elements of $\Gamma_R(x)$, $R\ge 0$, with $\operatorname{def}_{w_D}(v)\ne 0$, then $d\le C_1(1+R)$.
\end{lemma}

\begin{proof}
This is the argument of Chen, Hurtado and Lee~\cite{CHL25}. The defect $\alpha$ is a nonzero element of~$\Ok$. Outside the places of the embeddings in $S$, whose total degree $s'$ is at most $2s$, we have $\abs\alpha\le 1/2$. At those places $\abs\alpha\le e^M$ with $M=O(1+R)$, since the word has fixed length. The product formula gives $1\le\abs{N_{k/\Q}\alpha}\le e^{s'M}2^{-(d-s')}$, so $d\le 2s(1+2M)$.
\end{proof}

\begin{lemma}\label{lem:witness}
For every $n$ the defect $\operatorname{def}_{w_n}$ does not vanish identically on tuples in~$\Gamma$.
\end{lemma}

\begin{proof}
Work in the block of $\g_\C$ attached to one embedding occurring in~$\g$. Let $a(t)=\exp(t\ad x_0)$ for a fixed $x_0\in\g_k\setminus\{0\}$. If two curves have expansions $1+t^i\ad x+o(t^i)$ and $1+t^j\ad y+o(t^j)$ with $x,y\in\g_k\setminus\{0\}$, choose $c\in\Gamma$ with $[x,cy]\ne 0$, which is possible because $\Gamma$ spans $\Mat_D(k)$. The commutator of the first curve with the conjugate of the second then has leading term $t^{i+j}\ad[x,cy]$. Choosing conjugators greedily up the tree gives a curve with nonzero leading term $\ad z$. For $u\in\Gamma$ with $\tr(\ad z\cdot u)\ne 0$ the defect is nonzero for small $t>0$. Since the defect is linear in $\tau_{q_n}$ of each variable, density transfers nonvanishing from $G$ to~$\Gamma$ (\lean{GapTheory/InfWitness}, \lean{AdjWitness}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:deg}]
Since $D\le\dim\g$ we may fix~$D$. If $\good{q_D}{R}$ is nonempty, then so is the analogous set for envelopes over $k$ in the $q_D$-th tensor power of $k\oplus\g_k\oplus\g_k^*$. The analogue over $k$ of Lemma~\ref{lem:escape}, together with Lemmas~\ref{lem:height} and~\ref{lem:witness}, gives $d\le C_2(1+R)$ (\lean{GapTheory/ArithDegree}, \lean{AdjReduction}). Apply Proposition~\ref{prop:red} with $R=L=\eta d$ for small $\eta>0$. For $d$ large the good set is empty and only the term $Ce^{-c\eta d}V$ remains.
\end{proof}

\section{The arithmetic bound through orbits of short families}\label{sec:orb}

\subsection{The overgroup}

\begin{definition}\label{def:delta}
Let $\Delta\subset G$ be the group of elements realized by $k$-automorphisms of $\g_k$ that normalize the order $\Ok[\Gamma]$, and put $J=[\Delta:\Gamma]$.
\end{definition}

\begin{lemma}\label{lem:idx}
The index $J$ is finite.
\end{lemma}

\begin{proof}
Automorphisms normalizing a full lattice of matrices have bounded denominators, so $\Delta$ meets the stabilizer of the lattice $\Lambda$ of Section~\ref{sec:rat} in finite index. Apply Lemma~\ref{lem:index}.
\end{proof}

\subsection{Rich families}
For a family $b=(b_i)$ of $D^2$ matrices in $\Mat_D(k)$ let $\disc(b)=\det(\tr b_ib_j)$. If $\disc(b)\ne 0$, Cramer's rule writes $\disc(b)\,T=\sum_i c_i(T)b_i$ for every matrix $T$, where each $c_i(T)$ is a combination of the traces $\tr(b_jT)$ with coefficients from the adjugate of the Gram matrix.

\begin{definition}\label{def:rich}
A \emph{rich family} with $N$ extra slots is a family $t$ of $D^2+D^4+N$ elements of $\Gamma$ whose first $D^2$ members form a basis $b$ of $\Mat_D(k)$ with $\disc(b)\ne 0$ and whose conjugation operators $X\mapsto t_iXt_i^{-1}$ span a space containing all derivations $X\mapsto[\ad z,X]$, $z\in\g_k$. We write $\mathcal F_R(t)=\{x\in G:t_i\in\Gamma_R(x)\text{ for all }i\}$.
\end{definition}

\begin{lemma}\label{lem:richfam}
If $q\ge 2$ and $x\in\good{q}{R}$, there is a rich family $t$ with $x\in\mathcal F_{D^4R}(t)$ whose extra slots are filled with~$1$.
\end{lemma}

\begin{proof}
By the density argument of Lemma~\ref{lem:density} applied to conjugation on matrices, the conjugation operators of $\Gamma$ span all derivations $X\mapsto[\ad z,X]$. Conjugation is linear in the second tensor power, so the same holds for the monoid generated by $\Gamma_R(x)$, hence for products of length at most $D^4$, and $D^4$ of them suffice.
\end{proof}

\begin{lemma}[Rigidity]\label{lem:rigid}
Let $t$ be a rich family and $a\in\GL_D(k)$. If every $at_ia^{-1}$ is an automorphism of $\g_k$, then conjugation by $a$ on $\Mat_D(k)$ coincides with conjugation by some $k$-automorphism of~$\g_k$.
\end{lemma}

\begin{proof}
Let $[\cdot,\cdot]'$ be the pullback of the bracket by $a$, so that every $t_i$ preserves both brackets. The two Killing forms are invariant under a spanning family and are therefore proportional. The operators on matrices that act on $\ad\g_k$ and on $\ad'\g_k$ through one and the same matrix form a vector space containing the conjugation operators of the~$t_i$. For $X\mapsto[\ad z,X]$ that matrix is $\ad z$, so $[\ad z,\ad'x]=\ad'[z,x]$, that is, $\ad z$ is a derivation of the second bracket. The trilinear form $\omega(x,y,w)=\kappa([x,y]',w)$ is then alternating and invariant. Combining four instances of invariance shows that each $\ad'x$ is a derivation of $\g_k$, say $\ad'x=\ad(Tx)$. The map $T$ commutes with $\ad\g_k$ and is a scalar by Schur's lemma. Hence conjugation by $a$ preserves $\ad\g_k$ and is induced by an automorphism.
\end{proof}

\subsection{Volume and number of families}

\begin{lemma}\label{lem:tuplevol}
There is $C$ such that the following holds. Let $b$ be a family of $D^2$ automorphisms of $\g_k$ realized in $G$, with $\tr(b_ib_j)\in\Ok$ and $\disc(b)\ne 0$. For $R\ge 0$ the set of points of $G$ moved by at most $R$ by every member has diameter at most $C(R+d)$ and measure at most~$\E{C}$.
\end{lemma}

\begin{proof}
On each block of $\g_\C$ a point $x$ induces a norm through the action of~$x^{-1}$. Expanding a rank one operator $u\otimes\varphi$ in the basis $b$ compares any two norms in which the members of $b$ are bounded, up to scaling and a loss controlled by $\abs{\disc(b)}^{-1}$. The scaling is removed because a matrix preserving the Killing form cannot contract every vector. Since $\disc(b)$ is a nonzero algebraic integer of controlled size at each embedding, $\log^+\abs{e(\disc b)}^{-1}=O(R+d)$. The volume bound follows from Lemma~\ref{lem:oplen}. See \lean{OrbitGeom/Span}, \lean{Pinned} and \lean{TupleVolC}.
\end{proof}

\begin{lemma}\label{lem:count}
For fixed $N$ there is $C$ such that for $R\ge 0$ the rich families $t$ with $N$ extra slots and $\mathcal F_R(t)\ne\emptyset$ lie in at most $\E{C}$ orbits under conjugation by~$\Delta$.
\end{lemma}

\begin{proof}
The traces $\tr(b_ib_j)$ and $\tr(b_ib_jb_l)$ determine the structure constants of $\Mat_D(k)$ in the basis $b$, hence $b$ up to conjugacy in $\GL_D(k)$ (\lean{LieArith/TraceInv}, \lean{OrbitGeom/TraceConj}). These are algebraic integers of logarithmic height $O(R+d)$, so there are at most $\E{C}$ classes.

Inside the class of $b_0$, pull $\Ok[\Gamma]$ back along a conjugator from $b_0$ to~$b$. The result is a lattice between the $\Ok$-span of $b_0$ and its dual for the trace form, and there are at most $\abs{N_{k/\Q}\disc(b_0)}^{D^4}\le\E{C}$ such lattices. Two families with the same pulled-back lattice are conjugate by an element normalizing $\Ok[\Gamma]$. The remaining members are determined by the traces of their products with the~$b_i$, which again take at most $\E{C}$ values. By Lemma~\ref{lem:rigid} the conjugator $f$ may be taken to be a $k$-automorphism.

The realization of $f$ need not lie in the identity component~$G$. If $f$ carries a family moving $x$ little to one moving $y$ little, the comparison of Lemma~\ref{lem:tuplevol} bounds the entries of $y^{-1}fx$ and its inverse by $\E{C}$. Automorphisms of $\g$ of this size meet at most $\E{C}$ cosets of~$G$, and families whose conjugators fall in the same coset are $\Delta$-conjugate (\lean{OrbitGeom/Cosets}, \lean{Normz}).
\end{proof}

For a class $\mathcal W$ of rich families let $\mathcal R_{\mathcal W}(R)$ be the union of the sets $\mathcal F_R(t)$ over $t\in\mathcal W$. We say that $\mathcal W$ has \emph{at most $m$ orbits at radius $R$} if every $\Delta$-orbit contains at most $m$ orbits under $\Gamma$ of families $t\in\mathcal W$ with $\mathcal F_R(t)\ne\emptyset$.

\begin{proposition}[Orbit bound]\label{prop:orb}
For fixed $N$ there is $C$ such that for every class $\mathcal W$ of rich families with $N$ extra slots, $R\ge 0$ and $m\ge 0$, if $\mathcal W$ has at most $m$ orbits at radius $R$ then $\vol(\mathcal R_{\mathcal W}(R))\le m\,\E{C}$.
\end{proposition}

\begin{proof}
The volume is at most the sum of $\mu(\mathcal F_R(t))$ over representatives of the $\Gamma$-orbits. Combine Lemmas~\ref{lem:tuplevol} and~\ref{lem:count}.
\end{proof}

The number of $\Gamma$-orbits inside the $\Delta$-orbit of $t$ is at most the number of cosets $h\Gamma$ in $\Delta/\Gamma$ fixed by all members of~$t$, and in particular at most~$J$.

\subsection{Two estimates and their combination}
A \emph{probe} consists of integers $q,M$, a constant $\lambda\ge 0$ and a condition on $M$-tuples in $\Gamma$ such that for every $x\in\good{q}{R}$ some tuple satisfying the condition lies in $\Gamma_{\lambda(R+d)}(x)$.

\begin{proposition}[Level bound]\label{prop:save}
There are $q,N$, $\lambda,C,\varepsilon\ge 0$ and $a>0$ such that every $\Gamma$ admits a class $\mathcal W$ of rich families with $N$ extra slots satisfying, for all $R\ge 0$, $\good{q}{R}\subset\mathcal R_{\mathcal W}(\lambda(R+d))$ and having at most $\E{C}\,\delta^{\varepsilon}J^{1-a}$ orbits at radius~$R$.
\end{proposition}

\begin{proposition}[Covolume bound]\label{prop:base}
There are a probe, $C\ge 0$ and $\beta_0>0$ such that for every $\Gamma$, $R\ge 0$ and $x\in G$ lying in $\mathcal F_R(t)$ for some rich family and moved by at most $R$ by some tuple passing the probe,
\[
J\,\delta^{\beta_0}\le\E{C}\,V.
\]
\end{proposition}

Proposition~\ref{prop:save} is proved in Sections~\ref{sec:cover} and~\ref{sec:level}. Proposition~\ref{prop:base} is proved for $D\le 3$ in Section~\ref{sec:quat} and for $D>3$ in Sections~\ref{sec:torus}--\ref{sec:res}; the two probes are joined by concatenation.

\begin{proof}[Proof of Proposition~\ref{prop:arith} from Propositions~\ref{prop:save} and~\ref{prop:base}]
Take $q$ at least $2$ and at least the exponents in both propositions. If $\good{q}{R}$ contains a point, Proposition~\ref{prop:base} applies at a radius $O(R+d)$. The class $\mathcal W$ has at most $\min(J,\E{C}\delta^{\varepsilon}J^{1-a})$ orbits. Put $s=\min(1,\beta_0/(2(\varepsilon+1)))$ and $\alpha_0=\min(sa,1/2)$. Let $m$ be this minimum. Bounding it by a geometric mean,
\[
\log m\le c_1+s\varepsilon\log\delta+(1-sa)\log J\le c_1+\tfrac{\beta_0}2\log\delta+(1-\alpha_0)\log J,
\]
where $c_1=O(R+d)$. Since $\log J+\beta_0\log\delta\le c_3+\log V$ with $c_3=O(R+d)$ and $(1-\alpha_0)\beta_0\ge\beta_0/2$, this gives $m\le\E{C}V^{1-\alpha_0}$. Apply Proposition~\ref{prop:orb}.
\end{proof}

\section{An explicit cover for the level bound}\label{sec:cover}

The level bound is proved inside an explicit model of the simply connected cover. This section constructs the cover and collects the properties used in Section~\ref{sec:level}.

\subsection{Strongly regular elements and the Lie lattice}
For a square matrix $A$ let $\mathcal H_j(A)=\det(\tr A^{a+b})_{0\le a,b<j}$. In characteristic zero this Hankel determinant is nonzero exactly when $A$ has at least $j$ distinct eigenvalues. Let $m_0$ be the number of roots of $\g_{\bar k}$ and let $\pi(g)\in\g_k$ be the projection of $g\in\Mat_D(k)$ along the Killing form, characterized by $\kappa(\pi(g),y)=\tr(g\ad y)$. The \emph{regularity test} is $\operatorname{reg}(g)=\mathcal H_{m_0+1}(\ad\pi(g))\,\mathcal H_{m_0+1}(g)$.

\begin{lemma}\label{lem:reg}
If an automorphism $g$ of $\g_k$ satisfies $\operatorname{reg}(g)\ne 0$, then the centralizer of $\pi(g)$ is a Cartan subalgebra, and over its splitting field $g$ is a point of the corresponding torus whose eigenvalues on the root spaces are pairwise distinct and different from~$1$. We call such $g$ \emph{strongly regular}. For suitable fixed $q$ and $\lambda$, every $x\in\good{q}{R}$ is moved by at most $\lambda(R+d)$ by a strongly regular element of~$\Gamma$.
\end{lemma}

\begin{proof}
The first factor makes $\pi(g)$ regular semisimple. Since $g$ fixes $\pi(g)$, it lies in the torus of its centralizer, and the second factor separates the eigenvalues. The test is a polynomial of bounded degree that does not vanish identically, so Lemma~\ref{lem:escape} applies (\lean{LieArith/Reg}, \lean{Curve}).
\end{proof}

For a strongly regular $\gamma\in\Gamma$ let $L=L_\gamma$ be the splitting field over $k$ of its characteristic polynomial. Then $[L:k]\le(\dim\g)!$. Below we fix a point $x$ lying in $\mathcal F_R(t)$ for a rich family $t$ and a strongly regular $\gamma\in\Gamma_R(x)$.

Let $\mathfrak L=\{y\in\g_k:\ad y\in\Ok[\Gamma]\}$. This is a full $\Ok$-lattice closed under the bracket and stable under~$\Delta$.

\begin{lemma}\label{lem:mod}
There is $C$ such that for $x,\gamma$ as above there is a nonzero $a\in\Ok$ with $\log\abs{N_{k/\Q}a}\le C(R+d)$ such that at every prime $v\nmid a$ the lattice $\mathfrak L$ is self-dual for the Killing form and $\Ok[\Gamma]_v=\operatorname{End}(\mathfrak L_v)$.
\end{lemma}

\begin{proof}
Some bounded power of $\gamma$ has nonzero projection to $\g_k$. Since $\gamma$ is strongly regular, $\ad\pi(\gamma^i)$ is a combination of powers of $\gamma$, and Cramer's rule on the Gram matrix of these powers gives a nonzero \emph{seed} $y_0\in\mathfrak L$ with $\ad y_0=\sum_i c_i\gamma^i$, the $c_i$ being integral of controlled size (\lean{GapTheory/CoreSeed}). Choose $D$ translates of $y_0$ under members of $b$ with nonzero Killing discriminant. The modulus is the product of this discriminant and $\disc(b)$.
\end{proof}

\subsection{The model and the cover}
Let $\mathsf C$ be the Cartan matrix of $\g_L$. For a dominant weight $\lambda$ the contravariant pairing between words in the lowering operators applied to a highest weight vector depends only on $\mathsf C$ and~$\lambda$. Choosing a canonical invertible maximal minor of this pairing gives a basis of the irreducible module of highest weight $\lambda$ in which all structure constants are rational with denominators depending only on $\mathsf C$ (\lean{WeightModel/Shap}, \lean{Coord}). Let $\rho_{\mathsf C}$ be the direct sum of the fundamental modules in these coordinates. It is a faithful block diagonal representation, and each block has determinant one on the group it generates. There are finitely many root systems of bounded size, so every constant attached to $\mathsf C$ is bounded in terms of~$D$.

\begin{lemma}\label{lem:model}
There is $C$ such that for $x,\gamma$ as above there are a rescaling of the root vectors identifying $\g_L$ with the split model and a nonzero $b\in\Ok$ with $\log\abs{N_{k/\Q}b}\le C(R+d)$ such that at every prime $w$ of $L$ not above a divisor of $b$, the representation $\rho_{\mathsf C}$ identifies $\mathfrak L\otimes\mathcal O_w$ with the preimage of the integral matrices, and its image generates all integral block diagonal matrices.
\end{lemma}

\begin{proof}
Project short translates of the seed onto the root lines by interpolation in the powers of $\gamma$, clearing the Vandermonde determinant of its eigenvalues. Choose simple root vectors $e_j,f_j$ in the lattice in this way and rescale so that they match the standard generators up to a factor dividing a power of their pairings. Short words in the generators then produce all matrix units inside the blocks up to a fixed power of that factor (\lean{WeightModel/Proj}, \lean{Lat}, \lean{Glob}).
\end{proof}

Let $\mathcal G(\bar k)$ be the group generated by the root groups of $\rho_{\mathsf C}$ over~$\bar k$. Its elements are recorded as pairs $(A,B)$ of a matrix in the representation and the automorphism $B$ it induces.

\begin{lemma}[Recognition]\label{lem:recog}
Let $f_j(A)$ be the matrix coefficient of $A$ at the highest weight vector of the $j$-th fundamental module, $\psi_0(B)$ the minor of $B$ on the positive roots and $\psi_j(B)$ the minor on the positive roots other than the $j$-th simple root. The relations
\[
\psi_0(B)=\Bigl(\prod_j f_j(A)\Bigr)^2,\qquad \psi_0(B)\prod_l f_l(A)^{(-\mathsf C_{jl})^+}=\psi_j(B)\prod_l f_l(A)^{(\mathsf C_{jl})^+}
\]
hold on $\mathcal G(\bar k)$. Conversely, let $(A,B)$ be a compatible pair, meaning that conjugation by $A$ induces $B$, with $A$ in a fixed ambient monoid in which the coefficients $f_j$ determine the central elements. Then $(A,B)$ lies in $\mathcal G(\bar k)$ if these relations hold for all its left translates by exponentials of positive vectors with natural number coordinates.
\end{lemma}

\begin{proof}
The relations are identities on the torus, are invariant under the two opposite unipotent groups, and extend by density of the big cell. The relations extend from integral translates to all translates, some translate has nonzero minors, and the relations then force the pair into the big cell (\lean{LieArith/CvRec}, \lean{CvWit}, \lean{CvGauss}, \lean{CvCell}).
\end{proof}

\begin{lemma}[Transfer]\label{lem:transfer}
There is a homomorphism $\Phi\colon\mathcal G(\bar k)\to H(\bar k)$, where $H$ is the group of Definition~\ref{def:cong}, compatible with the adjoint actions and given by fixed polynomials in the entries of the matrices.
\end{lemma}

\begin{proof}
The class of modules carrying a polynomial action of $\mathcal G$ is closed under tensor products and under passage to split quotients. Since every fundamental weight occurs as a highest weight in $\rho_{\mathsf C}$, every highest weight vector can be realized in this way, and so every module lies in this class (\lean{Shared/Tr}).
\end{proof}

The \emph{pre-cover} $\mathcal Y$ consists of the elements of $\mathcal G(\bar k)$ whose adjoint image lies in~$\Delta$. The action of $\Gal(\bar k/k)$ lifts to a semilinear action on $\mathcal G(\bar k)$. The \emph{cover} $\mathcal X\subset\mathcal Y$ is the subgroup of elements defined over $L$ and fixed by this action. On $\mathcal X$ the map $\Phi$ takes values in $H(k)$.

\begin{lemma}\label{lem:covidx}
There are $e\ge 1$ and $C$, depending only on~$G$, such that the $e$-th power of every element of $\Delta$ lies in the image of $\mathcal X$ and the index $I$ of this image satisfies $\log I\le C(R+d+\log\delta)$.
\end{lemma}

\begin{proof}
The index of the image of $\mathcal Y$ is at most $m_0!$, as in the first step of the proof of Lemma~\ref{lem:index}. Elements of $\mathcal Y$ conjugate matrix units inside blocks to matrices over $L$ with denominator dividing~$b$. As in Lemma~\ref{lem:index}, the elements defined over $L$ have index bounded by a count of Selmer classes in $L^\times/L^{\times n}$. For a modulus $a$ the number of such classes is at most $n^{[L:\Q]+\#S+1}h_L$, with $S$ the primes dividing $a$, and its logarithm is $O([L:\Q]+\log N a+\log\abs{\disc L})$ (\lean{GapTheory/CoreSel}, \lean{LiftBlk}). Finally, the cocycles of the lifted Galois action take values in the finite center and factor through $\Gal(L/k)$ (\lean{LieArith/CvPre}, \lean{CvRat}, \lean{Shared/Asm/Core}).
\end{proof}

\subsection{The interface}

\begin{definition}\label{def:shell}
For a prime $v$ of $k$ and a group $\mathcal X$ mapping to $\Delta$, let $\mathcal C_v(j)$ be the subgroup acting trivially on $\mathfrak L/v^j\mathfrak L$. A \emph{unipotent automorphism} of $\mathfrak L/v\mathfrak L$ is an automorphism of order dividing the residue characteristic. Given $a\in\Ok$ and $p_0$, the prime $v$ is \emph{good} if $v\nmid a$, $v$ is unramified over $\Q$ and its residue characteristic exceeds~$p_0$. An \emph{abstract cover} with exponent $e$, threshold $p_0$ and budget $\mathcal E$ consists of a group $\mathcal X$ with a homomorphism to $\Delta$, a nonzero modulus $a\in\Ok$, a finite set $S$ of primes, normal subgroups $\mathcal K_v(j)$ of finite index for $v\in S$, and depths $s_v,m_v$, such that, writing $\mathcal K_v^{\mathrm{sh}}=\mathcal K_v(s_v)$ and $\mathcal K_v^{\mathrm{dp}}=\mathcal K_v^{\mathrm{sh}}\cap\mathcal K_v(m_v)$:
\begin{enumerate}
\item the image of $\mathcal X$ contains the $e$-th power of every element of $\Gamma$ and has finite index of logarithm at most~$\mathcal E$;
\item $\log\abs{N a}\le\mathcal E$, and off $a$ the lattice $\mathfrak L$ is self-dual with $\Ok[\Gamma]_v=\operatorname{End}(\mathfrak L_v)$;
\item $\mathcal K_v^{\mathrm{sh}}\subset\mathcal C_v(1)$, and $\mathcal K_v^{\mathrm{sh}}\cap\mathcal C_v(n)\subset\mathcal K_v(m_v)$ for some~$n$;
\item every element lying in $\mathcal K_v(m_v)$ for all $v\in S$ maps into~$\Gamma$;
\item the sum of $\log[\mathcal C_v(1):\mathcal K_v^{\mathrm{sh}}]$ over the bad $v\in S$ is at most $\mathcal E$, and $[\mathcal C_v(1):\mathcal K_v^{\mathrm{sh}}]\le e$ at good $v\in S$;
\item for good $v\in S$ there are a finite set $T\not\ni v$ and $n$ such that for every $k$-automorphism $g$ realized in $G$, normalizing $\Ok[\Gamma]$ and congruent to $1$ modulo $w^n$ on $\mathfrak L$ for $w\in T$, the power $g^e$ is the image of an element lying in $\mathcal K_w^{\mathrm{dp}}$ for all $w\in S\setminus\{v\}$;
\item for good $v\in S$, every subgroup $Y\subset\mathcal X$ whose reductions modulo $v$ include all unipotent automorphisms satisfies $\mathcal X=Y\mathcal K_v^{\mathrm{sh}}$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:shell}
There are a probe, $e\ge 1$, $p_0$ and $C,B\ge 0$ such that whenever a tuple passing the probe and a rich family both move some point by at most $R\ge 0$, there is an abstract cover with exponent $e$, threshold $p_0$ and budget $C(R+d)+B\log\delta$.
\end{proposition}

\begin{proof}
Take the cover $\mathcal X$ built from a short strongly regular element, with modulus the product of those in Lemmas~\ref{lem:mod} and~\ref{lem:model}. Let $\mathcal K_v(j)$ consist of the elements of $\mathcal C_v(1)$ all of whose conjugates are congruent to $1$ modulo $w^{j+1+\ell_w}$ at every prime $w$ of $L$ above~$v$, where the loss $\ell_w$ vanishes in large characteristic. Continuity of the polynomial map $\Phi$ provides $S$ and depths $m_v$ ensuring that $\Phi(g)\equiv 1\pmod N$. An element of $\mathcal C_v(1)$ is, at good primes, congruent modulo $w$ to a root of unity on each block, which bounds $[\mathcal C_v(1):\mathcal K_v^{\mathrm{sh}}]$ and shows that a fixed power of a sufficiently deep element is deep in the cover. Inside $\mathcal K_v^{\mathrm{sh}}$, triviality of the adjoint action modulo a high power of $v$ forces the matrix itself to be deep (\lean{GapTheory/LiftCg}, \lean{FiltLoc}, \lean{CoreFilt}). Property~(7) is Lemma~\ref{lem:absorb}.
\end{proof}

\subsection{Good primes}

\begin{lemma}\label{lem:gen}
Let a semilinear automorphism of Frobenius type act on $\mathcal G$ over an algebraically closed field of characteristic zero, preserving a Borel subgroup and a maximal torus. Every fixed point is a product of at most $8r+3$ exponentials of fixed vectors supported on positive or on negative roots, where $r$ is the rank.
\end{lemma}

\begin{proof}
Here Frobenius type means that $\sigma$ has order $m$ on the fixed field of $\sigma^m$ and that $c\,\sigma^m(s)=s$ has a nonzero solution for all $c\ne 0$. A fixed point enters the big cell after translation by the exponential of a fixed positive vector, and its Gauss factors are fixed. Fixed torus points are decomposed along orbits of simple roots, and on each orbit they are obtained from products of an upper and a lower exponential in components of type $A_1$ and $A_2$ (\lean{Shared/Gen}).
\end{proof}

\begin{lemma}[Absorption]\label{lem:absorb}
In large residue characteristic, at a prime $v$ off $b$ at which $\mathfrak L$ is self-dual, every subgroup $Y\subset\mathcal X$ whose reductions include all unipotent automorphisms of $\mathfrak L/v\mathfrak L$ satisfies $\mathcal X=Y\mathcal K_v^{\mathrm{sh}}$.
\end{lemma}

\begin{proof}
Intertwiners between the model and its Galois twists certify that an element is fixed by the lifted action. Reduced modulo $w$, a primitive intertwiner for a Frobenius element certifies that the reduction is fixed by the lifted Frobenius. Over a field of characteristic zero that is the fixed field of a Frobenius-type automorphism and satisfies the Chevalley--Warning property, the automorphism stabilizes a Borel pair and Lemma~\ref{lem:gen} applies. The resulting statement, phrased through the polynomial relations of Lemma~\ref{lem:recog}, passes to large characteristic through ultraproducts. Two lifts of the same unipotent automorphism differ by a central element of order prime to $p$, so the lift of $p$-power order is unique and lies in the reduction of $Y$ (\lean{LieArith/CvItw}, \lean{CvBorel}, \lean{CvAbs1}, \lean{CvLoc1}, \lean{WeightModel/Nil}).
\end{proof}

\begin{proposition}[Strong approximation on the top layer]\label{prop:approx}
For each $e\ge 1$ there is $p_0$ with the following property. Let $\mathfrak M$ be a full lattice in $\g_k$ closed under the bracket and $v$ an unramified prime of residue characteristic above $p_0$ at which $\mathfrak M$ is self-dual and $\Ok[\Gamma]_v=\operatorname{End}(\mathfrak M_v)$. Let $T\not\ni v$ be a finite set of primes and $n\ge 0$, and let $U$ be the set of $k$-automorphisms normalizing $\Ok[\Gamma]$, preserving $\mathfrak M$ and congruent to $1$ modulo $w^n$ for $w\in T$. If a group $Y$ contains $g^e$ for all $g\in U$, then every unipotent automorphism of $\mathfrak M/v\mathfrak M$ is the reduction of an element of $Y\cap U$.
\end{proposition}

\begin{proof}
This is a form of strong approximation in the spirit of Nori~\cite{Nor87}. In $\mathfrak M/v\mathfrak M$ some adjoint operator has eigenvalue~$1$. Lift it and perturb by a multiple of $v$ to obtain a regular $h\in\g_k$. One eigenvalue of $\ad h$ is congruent to $1$ at a prime $w$ above $v$, as are its conjugates under the decomposition group, so their sum is nonzero and the centralizer of $h$ is isotropic at $v$ (\lean{WeightModel/Iso}).

Consider the group of $k$-automorphisms that are close to $1$ at all primes other than $v$ dividing a suitable integer. Its closure at $w$ is open in the group of points fixed by the decomposition group: it contains the powers of one nontrivial element close to $1$ and their conjugates under a spanning family (\lean{Shared/Exp/Open}). A rational point $s$ of the torus, with divisor supported above $v$ and nontrivial at $w$, normalizes this group, and conjugating by powers of $s$ puts into the closure all exponentials of vectors contracted by $s$ (\lean{Shared/Exp/Top}). Approximating gives one line of unipotents modulo $v$ in the reduction of $U$ (\lean{Shared/Exp/Main}). Conjugating by elements of $\Gamma$, which span all endomorphisms modulo~$v$, spreads this line to a spanning set of nilpotents, whose exponentials generate all unipotent automorphisms (\lean{LevelTheory/Spread}). Since the residue characteristic exceeds $e$, taking $e$-th powers does not change these lines.
\end{proof}

\section{The level bound}\label{sec:level}

In this section we prove Proposition~\ref{prop:save}. For subgroups $W,\mathcal H,\mathcal S$ of a group, with $\mathcal S$ normalizing $W$ and $\mathcal H$, write $\operatorname{fix}(W,\mathcal H,\mathcal S)$ for the number of cosets $x\mathcal H$ with $x\in W$ such that $[x,s]:=x^{-1}sxs^{-1}\in\mathcal H$ for all $s\in\mathcal S$. For a prime $v$ of $k$ let $q_v=\abs{\Ok/v}$.

\subsection{The witness}
For a finite family $(t_i)$ of invertible matrices let $\mathcal L_t$ be the operator on matrices
\[
\mathcal L_t(Y)=\sum_i\bigl(t_iYt_i^{-1}+t_i^{-1}Yt_i-2Y\bigr)+(\tr Y)\,1,
\]
and call $\det\mathcal L_t$ the \emph{Laplacian determinant} of the family.

\begin{lemma}\label{lem:wit}
For each $e\ge 1$ there is a probe whose tuples $(u_0,\dots,u_n)$, $n=\dim\g$, satisfy $\det\mathcal L_{(u_i^e)}\ne 0$ and $\operatorname{reg}(u_0^e)\ne 0$.
\end{lemma}

\begin{proof}
For a suitable family of exponentials in $G$ the kernel of the sum in $\mathcal L_t$ consists of the matrices commuting with the Lie algebra, so on each absolutely simple block the trace term makes $\mathcal L_t$ invertible. Adjoining a point near $1$ on the one-parameter group through a regular vector preserves this and makes the regularity test nonzero. The product of the two tests is a polynomial of bounded degree in each variable, and since points on one-parameter groups have $e$-th roots it does not vanish identically on $e$-th powers. Lemma~\ref{lem:escape} applies (\lean{LevelTheory/LapWitness}, \lean{LapPow}, \lean{RegWit}).
\end{proof}

\subsection{Deep levels}

\begin{lemma}[Graded bound]\label{lem:graded}
Let $\mathcal O$ be a discrete valuation ring with uniformizer $\varpi$ and residue field of size $q$, and let a group act through $\rho$ on a free $\mathcal O$-module of rank $n$ by matrices of determinant one. Let $W_j=\{x:\rho(x)\equiv 1\pmod{\varpi^j}\}$. Let $(t_i)$ be a finite family generating $\mathcal S$ with $0\ne\det\mathcal L_t$ dividing $\varpi^c$. For every subgroup $\mathcal H$ normalized by $\mathcal S$ and containing some $W_N$,
\[
\operatorname{fix}(W_1,\mathcal H,\mathcal S)\le q^{2cn^2}.
\]
\end{lemma}

\begin{proof}
Put $\ell(x)=\rho(x)-1$ and $L_j=\varpi^j\Mat_n(\mathcal O)$, and let $\Psi(x)$ be the product of the commutators $[x,t_i]$ and $[x,t_i^{-1}]$. For $x\in W_j$, $j\ge 1$, the map $\ell$ is additive modulo $L_{2j}$, and $\ell(\Psi(x))\equiv\mathcal L_t(\ell(x))\pmod{L_{2j}}$ because $\tr\ell(x)\in\varpi^{2j}\mathcal O$ for matrices of determinant one. Moreover $\mathcal L_t$ is injective and $L_{j+c}\subset\mathcal L_t(L_j)$.

The argument uses only these properties. We descend through the layers, replacing $\mathcal H$ by a conjugate $z\mathcal Hz^{-1}$ in each fiber. The first $c$ layers contribute at most $q^{cn^2}$. Now let $j>c$ and put $\mathcal H_j=\mathcal H\cap W_j$ and
\[
\mathcal Q_j=\{x\in\mathcal H_j:\ell(x)\in\mathcal L_t(L_j)\}.
\]
Since $2j\ge j+1+c$, the errors lie in $\mathcal L_t(L_{j+1})$, so $\mathcal Q_j$ is a group, $\mathcal H_{j+c}\subset\mathcal Q_j$, and $\Psi(x)\in\mathcal Q_j$ whenever $x\mathcal H$ is fixed. The map $(x,h)\mapsto\Psi(xh)$ sends pairs of a fixed coset in the layer $W_j/W_{j+1}\mathcal H_j$ and a class $h\in\mathcal H_j/\mathcal H_{j+1}$ injectively into $\mathcal Q_j/\mathcal Q_{j+1}$. Hence the number of fixed cosets in this layer is at most $[\mathcal Q_j:\mathcal Q_{j+1}]/[\mathcal H_j:\mathcal H_{j+1}]$. Taking $N>c$ and multiplying over $c<j<N$, the product telescopes to
\[
\frac{[\mathcal Q_{c+1}:W_{N+c}]\,[W_N:W_{N+c}]}{[\mathcal H_{c+1}:W_{N+c}]}\le[W_N:W_{N+c}]\le q^{cn^2}.
\]
\end{proof}

This bound holds at every prime, for arbitrary subgroups, and requires no information on representation zeta functions; compare~\cite[Section~5.5]{Fra21}.

\subsection{The top layer}

\begin{lemma}[Fr\k{a}czyk]\label{lem:fraczyk}
Let $M$ be a finite group, $T\subset M$ an abelian subgroup, $K_1,\dots,K_w$ subgroups of $T$ and $\gamma\in T\setminus\bigcup_iK_i$. Suppose that for every $t\in T\setminus\bigcup_iK_i$ at most $c\abs T$ elements $u\in M$ satisfy $utu^{-1}\in T$. Then $\abs{\chi(\gamma)}\le 4^wc$ for every irreducible character $\chi$ of~$M$.
\end{lemma}

\begin{proof}
This is the argument of~\cite[Section~5.3, Theorem~6]{Fra21}. Averaging over conjugates and using $\sum_{g\in M}\abs{\chi(g)}^2=\abs M$ gives $\sum_{t}\abs{\chi(t)}^2\le c\abs T$, the sum running over $t\in T$ off the walls~$K_i$. Choose linear characters $\theta_i$ of $T$ trivial on $K_i$ with $\theta_i(\gamma)\ne 1$. The product of $\prod_i(1-\theta_i(\gamma)^l)$ over $l$ prime to $\abs T$ is a nonzero integer, so for some such $l$ the virtual character $\Theta=\prod_i(1-\theta_i^l)$ satisfies $\abs{\Theta(\gamma)}\ge 1$. It vanishes on the walls and $\abs\Theta^2\le 4^w$. A virtual character $f$ satisfies $\abs{f(\gamma)}\le\langle f,f\rangle_T$, and applying this to $f=\Theta\chi|_T$ gives the claim.
\end{proof}

\begin{lemma}\label{lem:rootdeg}
Let $u\colon\F\to M$ be a homomorphism from the additive group of a finite field to a finite group, and suppose that for every $s\in\F^\times$ some element of $M$ conjugates $u(y)$ to $u(s^my)$ for all $y$, where $m\ge 1$. Every irreducible character of $M$ that is nontrivial on $u(\F)$ has degree at least $(\abs\F-1)/m$.
\end{lemma}

\begin{proof}
The restriction to $u(\F)$ contains a nontrivial additive character together with its orbit under $m$-th powers, which has at least $(\abs\F-1)/m$ elements. This is a weak form of the bounds of Landazuri and Seitz~\cite{LS74}.
\end{proof}

\begin{lemma}\label{lem:chartop}
Let $M$ be a finite group and $\gamma\in M$. Suppose that $\abs{\chi(\gamma)}\le C$ for every irreducible character $\chi$ and that every nontrivial one has degree at least $\nu>0$. For every subgroup $\mathcal H\subset M$ normalized by $\gamma$, the number of cosets $x\mathcal H$ with $[x,\gamma]\in\mathcal H$ is at most $1+C[M:\mathcal H]/\nu$.
\end{lemma}

\begin{proof}
As in~\cite[Section~5.1]{Fra21}, expand in characters. The number of $x\in M$ with $[x,\gamma]\in\mathcal H$ equals $\sum_\chi\chi(\gamma)\sum_{h\in\mathcal H}\chi((h\gamma)^{-1})$. The inner sum has absolute value at most $\abs{\mathcal H}m_\chi$, where $m_\chi$ is the dimension of the $\mathcal H$-invariants, and $\sum_\chi m_\chi\deg\chi=[M:\mathcal H]$.
\end{proof}

\begin{lemma}\label{lem:locchar}
There is $p_1$ with the following property. Let $\F$ be a finite field of characteristic above $p_1$, let $\mathfrak h$ be a Lie algebra over $\F$ of dimension $D$ with nondegenerate Killing form, and let $M\subset\Aut(\mathfrak h)$ contain and be generated by all automorphisms of order dividing the characteristic. If $\operatorname{reg}(\gamma)\ne 0$, where $m_0$ is such that no adjoint operator on $\mathfrak h$ has more than $m_0+1$ distinct eigenvalues, then $\abs{\chi(\gamma)}\le 4^{D^2}D!$ for every irreducible character $\chi$ of $M$, and every nontrivial one has degree at least $(\abs\F-1)/2$.
\end{lemma}

\begin{proof}
In characteristic zero, over an algebraically closed field, the centralizer of a strongly regular automorphism $g$ is abelian. The $D^2$ matrix units in a root basis cut out, by commutation, walls avoided by $g$ such that every element off the walls is again strongly regular and is conjugated into the centralizer by at most $D!$ cosets. Likewise, over any field of characteristic zero, a nontrivial unipotent automorphism $u$ lies on the one-parameter group $y\mapsto\exp(y\log u)$, and products of five unipotent automorphisms rescale this group by any nonzero square. Both statements are expressed by conditions on finitely many matrices and pass to large characteristic through ultraproducts (\lean{LevelTheory/Ultra}, \lean{TorWall}, \lean{RootGrp}). Apply Lemmas~\ref{lem:fraczyk} and~\ref{lem:rootdeg}, noting that a nontrivial character of $M$ is nontrivial on some unipotent element.
\end{proof}

\subsection{Assembly}

\begin{lemma}\label{lem:chain}
Let $K_1,\dots,K_l$ be normal subgroups of finite index in a group $Z$, let $Z_i=K_1\cap\dots\cap K_i$, and let $\mathcal H\subset Z$ contain $Z_l$ and be normalized by $\mathcal S\subset Z$. Suppose that for each $i$, each intersection $W$ of groups $K_j$ with $j\ne i$ and each $\mathcal S$-stable subgroup $W\cap K_i\subset\mathcal H'\subset W$ one has $\log\operatorname{fix}(W,\mathcal H',\mathcal S)\le c_i(I)+\theta\log I$ with $I=[W:\mathcal H']$. Then $\log\operatorname{fix}(Z,\mathcal H,\mathcal S)\le\sum_ic_i(I_i)+\theta\log[Z:\mathcal H]$, where the indices $I_i=[Z_{i-1}:Z_i(\mathcal H\cap Z_{i-1})]$ have product $[Z:\mathcal H]$.
\end{lemma}

\begin{proof}
Group the fixed cosets according to their image modulo $Z_i\mathcal H$ and continue by induction in each fiber (\lean{LevelTheory/LevelChain}).
\end{proof}

\begin{proposition}\label{prop:lvl}
Fix $\alpha_1\in(0,1]$, $c_0\ge 0$ and $\beta_1>0$. There is $B\ge 0$ with the following property. Let a group $Z$ act on a full lattice in $k^n$ by matrices of determinant one, with congruence subgroups $\mathcal C_v(j)$, and let $\mathcal K_v^{\mathrm{dp}}\subset\mathcal K_v^{\mathrm{sh}}\subset\mathcal C_v(1)$ be normal subgroups of finite index for $v$ in a finite set $S$, such that $\mathcal K_v^{\mathrm{sh}}\cap\mathcal C_v(N_v)\subset\mathcal K_v^{\mathrm{dp}}$. Let $(t_i)$ be a family in $Z$ whose Laplacian determinant is a nonzero $a\in\Ok$, and let $S_0\subset S$. Assume that for $v\in S_0$, every intersection $W$ of groups $\mathcal K_w^{\mathrm{dp}}$ with $w\ne v$, and every subgroup $W\cap\mathcal K_v^{\mathrm{sh}}\subset\mathcal H'\subset W$ normalized by the $t_i$, with index $I$, the number $F$ of fixed cosets satisfies $\log F\le(1-\alpha_1)\log I$, or else $\log I\ge\beta_1\log q_v$ and $\log F\le c_0+(1-\alpha_1)\log I$. Then for every subgroup $\mathcal H$ containing the $t_i$ and $\bigcap_{v\in S}\mathcal K_v^{\mathrm{dp}}$,
\begin{multline*}
\log\operatorname{fix}(Z,\mathcal H,\langle t_i\rangle)\le Bd+2n^2\log\abs{Na}\\
+\sum_{v\in S\setminus S_0}\bigl(n^2\log q_v+\log[\mathcal C_v(1):\mathcal K_v^{\mathrm{sh}}]\bigr)+\Bigl(1-\frac{\alpha_1}2\Bigr)\log[Z:\mathcal H].
\end{multline*}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:chain} with $\theta=1-\alpha_1$. At each prime split once more at $\mathcal K_v^{\mathrm{sh}}$. Below it, Lemma~\ref{lem:graded} costs $2n^2\operatorname{ord}_v(a)\log q_v$, which sums to at most $2n^2\log\abs{Na}$. Above it, use the hypothesis on $S_0$ and the trivial bound elsewhere. The constant $c_0$ is paid only at primes where the local index is at least $q_v^{\beta_1}$. For any $\eta>0$ a finite set of primes of $k$ has size at most $O_\eta(d)+\eta\sum\log q_v$, so half of the saving absorbs these constants (\lean{LieArith/Primes}, \lean{LevelTheory/GlobalLevel}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:save}]
Take the data of Proposition~\ref{prop:shell} and the probe of Lemma~\ref{lem:wit} for its exponent~$e$. The class $\mathcal W$ consists of the rich families whose extra slots hold tuples passing the two probes. The covering property follows from Lemma~\ref{lem:richfam}.

Fix $t\in\mathcal W$ and an abstract cover $\mathcal X$ for it, and let $Z\subset\mathcal X$ be the subgroup of elements of determinant one on~$\g_k$. If $\Delta_0\subset\Delta$ is the image of $Z$, the number of $\Gamma$-orbits in the $\Delta$-orbit of $t$ is at most $[\Delta:\Delta_0]$ times the number of cosets in $\Delta_0/(\Gamma\cap\Delta_0)$ fixed by the $e$-th powers of the members of $t$ (\lean{OrbitGeom/SubFix}). The first factor is at most $e^{1+\mathcal E}$. The second is bounded in $Z$ by Proposition~\ref{prop:lvl} applied to lifts of the $u_i^e$ and to the preimage of $\Gamma$, whose index is at most~$J$. The logarithm of the norm of the Laplacian determinant is $O(R+d)$ (\lean{LevelTheory/LapTrace}).

Let $S_0$ consist of the good primes of $S$ of sufficiently large residue characteristic at which the regularity test of $u_0^e$ remains nonzero. The other primes of $S$ divide one of the moduli, are ramified, or lie above small rational primes, so their total cost is $O(\mathcal E+R+d+\log\delta)$.

Now let $v\in S_0$ and let $M$ be the image of $Z$ in $\Aut(\mathfrak L/v\mathfrak L)$. Every unipotent automorphism is the $e$-th power of a commutator of unipotent automorphisms. By Proposition~\ref{prop:approx} and property~(6) of Definition~\ref{def:shell} it is therefore the reduction of an element of $Z$ that is deep at all other primes. By property~(7), $M$ is generated by unipotent automorphisms, every intersection $W$ as in Proposition~\ref{prop:lvl} maps onto $M$, and a subgroup $\mathcal H'$ mapping onto $M$ equals~$W$. Otherwise the image of $\mathcal H'$ in $M$ has index $I'\in(q_v^{1/2},q_v^{n^2}]$, and Lemmas~\ref{lem:chartop} and~\ref{lem:locchar}, with a factor $e$ for the kernel, give $F\le e(1+CI'/q_v)$. Since $I'/q_v\le I'^{\,1-1/(n^2+1)}$, the hypothesis of Proposition~\ref{prop:lvl} holds with $\alpha_1=1/(n^2+1)$ and $\beta_1=1/2$ (\lean{LevelTheory/ShellLvl}, \lean{ShellSave}). Collecting terms gives the proposition with $a=1/(2(n^2+1))$.
\end{proof}

\section{The covolume bound in dimension three}\label{sec:quat}

Both cases of Proposition~\ref{prop:base} rest on the following packing estimate.

\begin{lemma}\label{lem:pack}
There is $c>0$ such that for every finite family $(y_i)_{i\in I}$ of points of $G$ and $m\ge 0$, if for each $i$ there are at most $m$ pairs $(h,j)\in\Delta\times I$ with $\operatorname{dist}(y_i,hy_j)\le 2$, then $c\,J\abs I\le mV$.
\end{lemma}

\begin{proof}
Place a ball of radius $1$ around each translate of each $y_i$ under a set of representatives of $\Gamma\backslash\Delta$. These balls cover each point of $\Gamma\backslash G$ with multiplicity at most~$m$ (\lean{Shared/Tor/Vol}).
\end{proof}

\begin{proposition}\label{prop:quat}
There is $C$ such that $J\delta^{1/2}\le\E{C}V$ whenever $D\le 3$ and some point lies in $\mathcal F_R(t)$ for a rich family $t$ and $R\ge 0$.
\end{proposition}

Fix such a point~$x$. For $z\in k$ write $\operatorname{house}(z)=\max_\sigma\abs{\sigma z}$ and $N(z)=\abs{N_{k/\Q}z}$. Let $u$ be the volume of the unit ball in $k\otimes\R$ divided by the covolume of $\Ok$, so that $2^d\le u\,\delta^{1/2}\le 4^d$.

\subsection{A short quaternion model}
A nonzero semisimple Lie algebra of dimension at most three has dimension three and satisfies $[y,[z,w]]=\tfrac12(\kappa(y,z)w-\kappa(y,w)z)$ (\lean{GapTheory/QTri}). Any two orthogonal anisotropic vectors $f_1,f_2$ therefore identify $\g_k$ with the pure quaternions in $\mathcal B=(a,b)_k$, where $a=\kappa(f_1,f_1)/8$, $b=\kappa(f_2,f_2)/8$ and $f_3=\tfrac12[f_1,f_2]$. Write $\operatorname{nrd}$ for the reduced norm, $\Ad(y)$ for conjugation by $y\in\mathcal B^\times$, and $\mathcal O=\Ok+\Ok f_1+\Ok f_2+\Ok f_3$ for the standard order. Every automorphism of $\g_k$ is of the form $\Ad(y)$. For $y\in\mathcal B^\times$ put $\omega_i(y)=\operatorname{trd}(yf_i)$, with $f_0=1$. The quantities $\omega_i(y)^2/\operatorname{nrd}(y)$ depend only on $M=\Ad(y)$: they equal $\tr M+1$ for $i=0$ and $\tfrac12\tr(M(\ad f_i)^2)-\tfrac18\kappa(f_i,f_i)(\tr M+1)$ otherwise (\lean{GapTheory/QMod}, \lean{QAlg}).

\begin{lemma}\label{lem:qframe}
There are such a model and numbers $\eta_\sigma\ge 0$ with $\sum_\sigma\eta_\sigma=O(R+d)$ such that $a,b\in\Ok$ and $\abs{\sigma a},\abs{\sigma b}\le e^{\eta_\sigma}$; for every $y\in\mathcal B^\times$ with $\Ad(y)$ realized by $g\in G$ with $\operatorname{disp}(g,x)\le 4$ one has $\abs{\sigma(\omega_i(y)^2/\operatorname{nrd}y)}\le e^{\eta_\sigma}$; and for every $y$ with $\Ad(y)$ in $\Delta$ the elements $8ab\,\omega_i(y)^2/\operatorname{nrd}(y)$ are integral.
\end{lemma}

\begin{proof}
For $\gamma\in\Gamma$ the matrix $\gamma-\gamma^{-1}$ equals $\ad\xi_\gamma$ for some $\xi_\gamma\in\g_k$. Among sums of at most two such vectors for $\gamma$ among the first nine members of $t$, find $y_1,y_2$ with $y_1$ and $w=[y_1,y_2]$ anisotropic, and put $f_1=4y_1$, $f_2=4w$. Each $\ad f_i$ is then a bounded integral combination of elements of $\Gamma_{3R}(x)$, which gives all three properties (\lean{GapTheory/QFrame}, \lean{QGauge}).
\end{proof}

Choose $l\in k^\times$ with $\abs{\sigma l}^2\ge e^{\eta_\sigma}$ for all $\sigma$, $N(l)\ge 1$ and $\log N(l)=O(R+d)$.

\subsection{Labels}
For an integer $T\ge 1$ put $\mathcal T=T^{2d}$. A \emph{label} is an element $y\in\mathcal O$ such that $\operatorname{house}(\operatorname{nrd}(y)/l^2-T^2)\le T^2/4$ and the lattice of vectors $(\omega_i(\bar yz)/(l\operatorname{nrd}y))_i$, $z\in\mathcal O$, contains four $k$-independent vectors whose size is bounded by a constant depending only on~$k$. A set of labels is \emph{separated} if no two lie in the same left coset of the group of norm one elements of~$\mathcal O$.

\begin{lemma}\label{lem:supply}
For all sufficiently large $T$ there is a separated set of at least $u\,\mathcal T^2/\E{C}$ labels.
\end{lemma}

\begin{proof}
In both cases we take the norms $\nu$ in a fixed progression $\nu_0+m\Ok$ meeting the shell, of which there are about $u\,\mathcal T$, and for each $\nu$ about $N(\nu)$ labels (\lean{GapTheory/QSup}).

If $\mathcal B$ is split, choose matrix coordinates in which the first idempotent has controlled denominator, and take the upper triangular matrices with diagonal $(2ab,2ab\nu)$ and off-diagonal entry running over residues modulo $\nu$ in a suitable ideal. The existence of short vectors in the lattice attached to a label follows by Minkowski's second theorem from a lower bound on the shortest vector of an associated rank two lattice. Only boundedly many residues violate this lower bound (\lean{GapTheory/QMx}, \lean{QSplit}, \lean{QLat}).

If $\mathcal B$ is a division algebra, nonzero elements of $\mathcal O$ have norm of absolute value at least $1$ and every right ideal contains uniformly short vectors, so every $y\in\mathcal O$ of norm in the shell is a label for large~$T$. Choose $s\in\Ok$ such that $s^2-a$ is a unit at every prime dividing $2ab$, and take $\nu\in s^2-a+8a^2b\,\Ok$. Then $s^2-\nu$ lies in the square class of $a$ at these primes and is negative at every real place for large~$T$. By the local-global principle for embeddings of quadratic fields~\cite[Proposition~14.6.7]{Voi21}, some $y\in\mathcal B$ has norm~$\nu$. At each prime dividing $\nu$ there is a local family of integral elements of norm $\nu$ in distinct left cosets, indexed by residues modulo~$\nu$. Since $\mathcal B$ splits at some archimedean place, the group of norm one elements satisfies strong approximation, and multiplying $y$ on the left by suitable norm one elements realizes all combinations of these local choices (\lean{GapTheory/QDiv}, \lean{QDivA}, \lean{QDivL}).

The local-global principle uses the Hasse norm theorem for quadratic extensions~\cite[Chapter~VIII, Theorem~3.1]{Mil}, proved through the first and second inequalities of class field theory~\cite[Chapter~VII, Sections~4 and~6]{Mil}, with the local norm index computed by a Herbrand quotient as in~\cite[Chapter~VIII, Section~4]{Ser79}. Strong approximation follows Platonov's argument~\cite{Pla69}. These modules come from~\cite{QuatPkg}; see Appendix~\ref{app:lean}.
\end{proof}

\subsection{Collisions}
After a choice of sign at each place, each label $y$ is joined to $1$ by a segment of units, so $\Ad(y)$ is realized by some $g_y\in G$ (\lean{GapTheory/QPath}).

\begin{lemma}\label{lem:coll}
Let $F$ be a separated set of labels. For every $z\in G$, the number of pairs $(h,y)\in\Delta\times F$ with $\operatorname{dist}(z,hg_yx)\le 2$ is at most $\E{C}\,h_k\,u^4\mathcal T^2$, where $h_k$ is the class number of~$k$.
\end{lemma}

\begin{proof}
Lift each $h\in\Delta$ to $w_h\in\mathcal B^\times$. By Lemma~\ref{lem:qframe} the norm of $w_h$ has even valuation outside the primes dividing $32a^2b^2$, so these norms fall into at most $2^{d+1}N(32a^2b^2)h_k$ square classes (\lean{GapTheory/QSel}).

Fix one class and one pair $(h_0,y_0)$ in it. For another pair $(h,y)$, the element $w_h'=\bar w_{h_0}w_h$ can be rescaled to have norm one, and then $8a^2b^2w_h'\in\mathcal O$. The quaternion $\bar y_0w_h'y$ moves $x$ by at most $4$, so by Lemma~\ref{lem:qframe} and the choice of $l$ the vector $(\omega_i(\bar y_0w_h'y)/(l\operatorname{nrd}y_0))_i$ has size at most~$2$. The products $w_h'y$ lie in at most $N(8a^2b^2)^4$ cosets of~$\mathcal O$. In each coset, packing through the short independent vectors attached to $y_0$ bounds their number by a constant times $u^4N(l)^4N(\operatorname{nrd}y_0)^2$. Because $F$ is separated, the number of pairs with a given product is bounded by a power of $N(8a^2b^2)$ (\lean{GapTheory/QOver}, \lean{QOver2}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:quat}]
Apply Lemma~\ref{lem:pack} to the points $g_yx$ for $y$ in the set of Lemma~\ref{lem:supply}. With Lemma~\ref{lem:coll} this gives $J\le\E{C}h_ku^3V$. Now use $u\le 4^d\delta^{-1/2}$ and $h_k\le C^d\delta$ (\lean{LieArith/ClassNumber}).
\end{proof}

\section{The covolume bound in higher dimension}\label{sec:torus}

\begin{proposition}\label{prop:basehigh}
There are a probe and $C$ such that $J\delta^{1/4}\le\E{C}V$ whenever $D>3$, $R\ge 0$ and some $x\in G$ lies in $\mathcal F_R(t)$ for a rich family $t$ and is moved by at most $R$ by a tuple passing the probe.
\end{proposition}

The probe asks for one strongly regular element whose centralizer is an anisotropic torus. We spread out the packet of this torus and apply Lemma~\ref{lem:pack}. For a finite extension $L/k$ write $\varrho(L/k)=\abs{\disc L}/\abs{\disc k}^{[L:k]}$ for the norm of the relative discriminant.

\subsection{An anisotropic torus}
Let $\Sigma$ be the set of complex embeddings of $k$ that occur in~$\g$. For $g\in G$ let $A(g)=\bigotimes_{\sigma\in\Sigma}g_\sigma^{\otimes 2D}$, where $g_\sigma$ is the block of $g$ at~$\sigma$. The Hankel determinant of size $j$ of the sequence $\tr A(g)^{i+1}-\tr A(g)^i$ is nonzero exactly when $A(g)$ has at least $j$ distinct eigenvalues other than~$1$ (\lean{LieArith/Nodes}). The probe accepts $\gamma$ if both the regularity test and this determinant are nonzero at $\gamma$, for the largest $j$ at which this happens somewhere on~$G$.

\begin{lemma}\label{lem:aniso}
If $D>3$ and $\gamma\in\Gamma_R(x)$ passes this probe, then the centralizer $T$ of $\gamma$ is an anisotropic $k$-torus of rank $r\ge 2$, split by a Galois extension $L/k$ of bounded degree with $\log\varrho(L/k)\le C(R+d)$.
\end{lemma}

\begin{proof}
An absolutely simple Lie algebra of dimension greater than three has rank at least two. The relative discriminant of $L=L_\gamma$ is controlled by the norm of the Hankel determinant $\mathcal H_{m_0+1}(\gamma)$, whose logarithm is $O(R+d)$ (\lean{LieArith/TorDisc}, \lean{Height}).

Suppose $T$ has a nonzero Galois-invariant coweight. If some embedding of $k$ is missing from $\Sigma$, then $\g_k$ is compact there, so every eigenvalue of every $k$-point of $T$ has absolute value one at that embedding. This fails for the point at which each root takes the value $2$ raised to its pairing with the coweight.

Now suppose $\Sigma$ contains every embedding. Let $O$ be the Galois orbit of a simple root that pairs nontrivially with the coweight. Then $\sum_{\alpha\in O}\alpha\ne 0$ and $u=\prod_{\alpha\in O}\alpha(\gamma)$ is a unit of~$\Ok$. Hence $\prod_\sigma\sigma(u)^2=1$, and this product is an eigenvalue of $A(\gamma)$ attached to a nonzero weight. Choose a generic $y$ in the Lie algebra of $T$ over~$k$. For small $t\ne 0$ the element $\exp(t\ad y)$ passes the regularity test, and two weights of $A$ give equal eigenvalues on it only if they give equal eigenvalues on~$\gamma$. The weight just found gives a value different from~$1$ on $\exp(t\ad y)$, so $\exp(t\ad y)$ has more distinct eigenvalues other than~$1$, contrary to maximality (\lean{LieArith/Aniso}, \lean{Probe}).
\end{proof}

Let $Y$ be the coweight lattice and $Y_1\subset Y$ the coroot lattice of~$T$, and let $e=[Y:Y_1]$ be the determinant of the Cartan matrix.

\begin{lemma}\label{lem:aux}
There are a $\Gal(L/k)$-lattice $W$ of rank $q<r$ and an equivariant embedding $Y/Y_1\to W/eW$.
\end{lemma}

\begin{proof}
Let $W$ be the signed permutation lattice spanned by the nonzero characters $\chi\colon Y/Y_1\to\Z/e$, subject to the relation that the basis vector for $-\chi$ is the negative of that for~$\chi$. Evaluating characters embeds $Y/Y_1$ in $W/eW$. There are $e$ characters, so $q<r$ as soon as $e\le r$, or $e=r+1$ and some $\chi\ne-\chi$. By the classification of irreducible root systems, taken from TauCeti~\cite{TauCeti}, one of these holds whenever $r\ge 2$ (\lean{LieArith/AuxW}, \lean{Datum}).
\end{proof}

\subsection{Realizing divisors}
We record a $k$-point $z$ of $T$ by the values $z_\alpha=\alpha(z)\in L^\times$ of the roots. Its divisor is $\operatorname{div}(z)_w=(\operatorname{ord}_w z_\alpha)_\alpha$ and its vector of logarithms is $\ell(z)=(\log\abs{\tau z_\alpha})_{\tau,\alpha}$, where $\tau$ runs over the embeddings of~$L$. Let $\mathcal U$ be the real span of the vectors $\ell(z)$. For a finite set $B$ of primes of $L$, a divisor $\mathfrak d$ is \emph{admissible} if it takes values in $Y_1$, vanishes outside the primes of $L$ off $B$ that split completely over $k$ and have absolute degree one, and has a positive multiple of the form $\operatorname{div}(z)$. Pairs $(\mathfrak d,u)$ and $(\mathfrak d',u')$ are \emph{$s$-near} if some $z\in T(k)$ satisfies $\operatorname{div}(z)=\mathfrak d-\mathfrak d'$ and $\abs{u-u'-\ell(z)}\le s$ in every coordinate.

\begin{lemma}\label{lem:real}
There is a finite set $B$ such that every admissible divisor $\mathfrak d$ admits a $k$-automorphism $a_{\mathfrak d}$ of $\g_k$, realized by some $g_{\mathfrak d}\in G$, with $a_{\mathfrak d}\gamma a_{\mathfrak d}^{-1}\in\Ok[\Gamma]$. If $a_{\mathfrak d}^{-1}ha_{\mathfrak d'}$ is a point $z$ of $T$ for some $h$ normalizing $\Ok[\Gamma]$, then $\operatorname{div}(z)=\mathfrak d'-\mathfrak d$.
\end{lemma}

\begin{proof}
Exclude the finitely many primes at which the root frame, the structure constants or $\Ok[\Gamma]$ behave badly. Let $H$ be the group of $k$-automorphisms realized in $G$ that normalize $\Ok[\Gamma]$ at the excluded primes and are integral at all other primes outside the support of~$\mathfrak d$. For each orbit of primes in the support, choose a point $z\in T(k)$ at which every root has nonzero order there and which is close to $1$ elsewhere, so that $z$ normalizes~$H$.

At a prime $w$ of the orbit the closure of $H$ is open: $\Gamma$ is infinite, so it contains a nontrivial element congruent to $1$ modulo $w^2$, and conjugating its powers by finitely many automorphisms whose $\Z$-span has finite index in the integral matrices fills every sufficiently deep layer (\lean{Shared/Tor/Span}, \lean{Open}). Conjugation by $z$ expands small elements of each root group, so the closure contains all root groups and hence the image of every coroot (\lean{Shared/Tor/Expand}). This is why divisors take values in~$Y_1$.

Approximate a torus point with divisor $\mathfrak d_w$ by an element of $H$ that is very close to $1$ on the other orbits, and multiply over the orbits. The product $a_{\mathfrak d}$ differs at each good prime from a torus point with divisor $\mathfrak d_w$ by an integral element on the left. The two claims follow (\lean{Shared/Tor/Fit}, \lean{Real}).
\end{proof}

\begin{lemma}\label{lem:geom}
Let $T$ be as in Lemma~\ref{lem:aniso}. There are $C$ and $B$ such that every finite family of pairs $(\mathfrak d_i,u_i)$, with $\mathfrak d_i$ admissible, $u_i\in\mathcal U$ and no two distinct pairs $4$-near, gives points $y_i\in G$ at each of which at most $\E{C}$ pairs $(h,j)\in\Delta\times I$ satisfy $\operatorname{dist}(y_i,hy_j)\le 2$.
\end{lemma}

\begin{proof}
For $u\in\mathcal U$ let $t(u)\in G$ act on the root spaces by $e^{-u_{\tau,\alpha}}$ (\lean{Shared/Tor/Arch}), and put $y_i=g_{\mathfrak d_i}t(u_i)x$. Fix $i$ and consider the automorphisms $f_p=a_{\mathfrak d_i}^{-1}ha_{\mathfrak d_j}$ for the pairs $p=(h,j)$ in question, together with $f_0=1$. Each conjugate $c_p=f_p\gamma f_p^{-1}$ moves $t(u_i)x$ by at most $R+4$, and its conjugate by $a_{\mathfrak d_i}$ lies in $\Ok[\Gamma]$.

Let $\mathfrak s$ be the subalgebra of elements of $\g_L$ whose adjoint operators lie in the algebra generated by the~$c_p$. It contains the Cartan subalgebra and is Galois stable. Since $T$ is anisotropic, the set of its roots is symmetric and the Killing form is nondegenerate on $\mathfrak s$ (\lean{Shared/Tor/Symm}). Choose $D^2$ words $b_l$ of length at most $D^2$ in the $c_p$ spanning the algebra. The traces $\tr(c_p^jb_l)$, $j<D$, determine the image under $f_p$ of a generic Cartan element, hence the coset $f_pT$ (\lean{Shared/Tor/Coll}). They are algebraic integers of logarithmic height $O(R+d)$, so at most $\E{C}$ cosets occur.

If $f_p^{-1}f_{p'}=z\in T(k)$, then $\operatorname{div}(z)=\mathfrak d_{j'}-\mathfrak d_j$ and the corresponding pairs are $4$-near, so $j=j'$ and $z$ has trivial divisor and logarithms of absolute value at most~$4$. There are at most $e^{Cd}$ such~$z$ (\lean{LevelTheory/TorGeom}).
\end{proof}

\subsection{Counting separated pairs}
The count is stated for abstract data. Let $L/k$ be Galois with group $\mathcal G$ acting by permutations on $\{1,\dots,m\}$, let $Y\subset\Z^m$ be the kernel of an integer matrix, stable under $\mathcal G$ and without nonzero invariant vectors, and let $Y_1=\{y\in Y:e\mid\Phi y\}$ for an integer $e>0$ and a matrix $\Phi$ that induces an equivariant map $Y\to W/eW$ into a $\mathcal G$-lattice $W=\Z^q$. A point is a $\mathcal G$-equivariant family in $(L^\times)^m$ killed by the matrix. Divisors, logarithms, admissibility and nearness are defined as above. We require that $[L:k]$, $m$, $q$ and $e$ be at most $n$ and that points have nontrivial absolute values at no more than $n$ embeddings.

\begin{proposition}[Torus count]\label{prop:torus}
For every $n$ and $\varepsilon>0$ there are $C,c\ge 0$ such that for all such data, every finite $B$ and every $s\ge 0$ there are $N$ pairs of an admissible divisor and a vector in $\mathcal U$, no two distinct ones $s$-near, with
\[
N(1+s)^c\ge e^{-Cd}\,\varrho(L/k)^{-C}\,\delta^{(r-q)/2-\varepsilon},\qquad r=\rk Y.
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:basehigh}]
Present $T$ through the values of the roots. Points of $T$ have trivial absolute values above the compact places, so the data satisfy the hypotheses with $n$ depending only on~$G$ (\lean{LieArith/Elem}). Apply Proposition~\ref{prop:torus} with $\varepsilon=1/4$ and $s=4$. Since $q<r$ the exponent is at least $1/4$, and $\varrho(L/k)^C\le\E{C'}$. Lemmas~\ref{lem:geom} and~\ref{lem:pack} finish the proof (\lean{LevelTheory/Base}).
\end{proof}

In the rest of this section constants depend only on $n$ and $\varepsilon$, and $\varrho=\varrho(L/k)$.

\subsection{Class numbers and regulators of Galois lattices}
By a $\mathcal G$-lattice we mean a stable subgroup $Z$ of $\Z^X$ for a finite $\mathcal G$-set~$X$.

\begin{lemma}\label{lem:fam}
Outside any finite set there is a finite family $S$ of $\mathcal G$-orbits of completely split primes of $L$ of absolute degree one such that, for every subgroup $H\subset\mathcal G$, the primes of $L^H$ below $S$ generate a subgroup of index at most $[L:k]$ in the class group.
\end{lemma}

\begin{proof}
The primes of $L^H$ with class in a subgroup of index $i$ have Dirichlet density $1/i$, and those split completely in $L$ have density at least $1/[L:k]$. The density statements come from TauCeti~\cite{TauCeti} (\lean{OrbitGeom/TDens}, \lean{TFull}).
\end{proof}

Let $\mathcal D\cong\Z[\mathcal G]^t$ be the group of divisors supported on the $t$ orbits of $S$ and $\mathcal P\subset\mathcal D$ the subgroup of principal divisors. For a $\mathcal G$-lattice $Z$ put
\[
h(Z)=[(Z\otimes\mathcal D)^{\mathcal G}:(Z\otimes\mathcal P)^{\mathcal G}].
\]
Let $\mathcal E$ be the logarithmic image of the units of $L$ in $\R^{\Omega}$, where $\Omega$ is the set of infinite places, enlarged to a full lattice by the invariant vector of multiplicities. The regulator $\operatorname{Reg}(Z)$ is the covolume of $(Z\otimes\mathcal E)^{\mathcal G}$ relative to $(Z\otimes\Z^\Omega)^{\mathcal G}$ (\lean{OrbitGeom/TEmb}, \lean{TRz}, \lean{Shared/Tm/Unit}).

\begin{lemma}\label{lem:normidx}
For every subgroup $H\subset\mathcal G$ the index $[\mathcal P^H:N_H\mathcal P]$ is at most $\exp(C(d+\log\varrho))$, and for every $\mathcal G$-lattice $Z$ of rank at most $n$ so is $[(Z\otimes\mathcal P)^{\mathcal G}:N_{\mathcal G}(Z\otimes\mathcal P)]$.
\end{lemma}

\begin{proof}
Consider a step $K\triangleleft H$ with $H/K$ cyclic of prime order~$p$, and let $\mathcal P_K$ be the divisors of elements of $L^K$. By Hilbert's Theorem~90 and the argument for the ambiguous class number formula, the classes of $K$-invariant divisors fixed by $H/K$, modulo $H$-invariant divisors, number at most $[L:k]\,p^{\omega+[L:\Q]}$, where $\omega$ is the number of ramified primes (\lean{OrbitGeom/TAmb}, \lean{TH90}, \lean{TCoh}). The module $\mathcal D$ is cohomologically trivial, and the Herbrand quotient of the finite module $\mathcal D/\mathcal P_K$ equals one (\lean{OrbitGeom/TCyc}). Climbing along such steps bounds both $[\mathcal P^H:N_H\mathcal P]$ and $[(\mathcal D/\mathcal P)^H:\mathcal D^H\mathcal P/\mathcal P]$ for $p$-groups~$H$, and Sylow subgroups give the bound for all~$H$ (\lean{OrbitGeom/TDev}, \lean{TGood}).

To pass to general $Z$ we work modulo a prime~$p$. The module $\mathcal V=\mathcal P/p\mathcal P$ has the class of $t$ regular representations in the Grothendieck ring. On a Sylow $p$-subgroup some norm in $\operatorname{End}(\mathcal V)$ differs from the identity by a map whose rank is controlled by $\dim\mathcal V^{H}/N_H\mathcal V$. A power of the induced norm over $\mathcal G$ is an idempotent $e_0$ with the same property (\lean{OrbitGeom/TSplit}). For a representation $F$ over $\F_p$, the dimension of $(F\otimes e_0\mathcal V)^{\mathcal G}$ is additive in $F$ and lies between the dimensions of the norms and of the invariants of $F\otimes\mathcal V$. Artin induction in the Grothendieck ring, from TauCeti~\cite{TauCeti}, reduces its comparison with $t\dim F$ to representations induced from cyclic subgroups of order prime to~$p$, where the dimension of the invariants of $F\otimes\mathcal V$ is known exactly (\lean{OrbitGeom/TProj}, \lean{TFrob}, \lean{TDefect}, \lean{TMod}). Summing along a chain of sublattices gives the second bound and shows that $[(Z\otimes\mathcal P)^{\mathcal G}:(Z'\otimes\mathcal P)^{\mathcal G}]$ differs from $[Z:Z']^t$ by at most a factor $[Z:Z']^{C(d+\log\varrho)}$ (\lean{OrbitGeom/TChain}, \lean{TNrm}, \lean{Shared/Tm/Gmb}).
\end{proof}

A \emph{mass} with constant $\theta\ge 0$ is a function $\mathfrak m$ on $\mathcal G$-lattices that is additive on direct sums, invariant under isomorphisms, and satisfies $\abs{\mathfrak m(Z)-\mathfrak m(Z')}\le\theta\log[Z:Z']$ for sublattices of finite index. By the preceding estimate $\mathfrak m(Z)=\log h(Z)+\log\operatorname{Reg}(Z)$ is a mass with $\theta\le C(d+\log\varrho)$ (\lean{OrbitGeom/TMass}, \lean{Shared/Tm/Mass}). Working with divisors on $S$ in this way avoids Tate--Nakayama duality.

\begin{lemma}\label{lem:mass}
For every $n$ and $\varepsilon>0$ there is $C$ such that for $[L:k]\le n$ and every $\mathcal G$-lattice $Z$ of rank at most $n$,
\[
\mathfrak m(Z)\le\tfrac12\rk Z\log\delta+C(d+\log\varrho)+\varepsilon\log\delta,
\]
and if $Z^{\mathcal G}=0$ also $\mathfrak m(Z)\ge\tfrac12\rk Z\log\delta-C(d+\log\varrho)-\varepsilon\log\delta$.
\end{lemma}

\begin{proof}
Fix one model for each isomorphism class of simple rational representations, cut out of $\Z[\mathcal G]$ by a multiple of an idempotent. Every simple lattice embeds in its model, and a short vector of the image gives an endomorphism of the model onto a sublattice of the image of controlled index (\lean{OrbitGeom/TJZ}). Decomposing up to isogeny, every mass is within $O(\theta)$ of the exactly additive function with the same values on the models (\lean{OrbitGeom/TModels}). Artin induction expresses a multiple of each model, up to isogeny, as an integral combination of the permutation lattices $\Z[\mathcal G/H]$ (\lean{OrbitGeom/TArtin}). Consequently, if a mass is within $\eta$ of $a\rk Z+b\rk Z^{\mathcal G}$ on all permutation lattices, it is within $C(\theta+\eta)$ of it on all lattices of rank at most~$n$ (\lean{Shared/Tm/Abs}, \lean{Unif}).

On $\Z[\mathcal G/H]$ the mass differs from $\log(h_{L^H}\operatorname{Reg}_{L^H})$ by $O(d+\log\varrho)$, by Lemmas~\ref{lem:fam} and~\ref{lem:normidx} (\lean{OrbitGeom/TFull}, \lean{Shared/Tm/Calib}). By the analytic class number formula the latter is $\tfrac12\log\abs{\disc L^H}+\log\kappa(L^H)+O([L:\Q])$, where $\kappa$ denotes the residue of the Dedekind zeta function at~$1$, and $\log\abs{\disc L^H}=[\mathcal G:H]\log\delta+O(\log\varrho)$. Proposition~\ref{prop:res} below, applied with coefficients $1$ and $-1$, shows that $\log\kappa(L^H)$ and $\log\kappa(L)$ differ by $O(d)+\varepsilon\log\abs{\disc L}$. For the upper bound on $\log\kappa(L)$ one covers a fundamental domain of the unit lattice, in each ideal class, using the small ideals in that class supplied by Minkowski's theorem; summing over classes gives $h_L\operatorname{Reg}_L\le C^{[L:\Q]}\abs{\disc L}^{1/2+\varepsilon}$ (\lean{LieArith/Regulator}). Take $a=\tfrac12\log\delta$ and $b=\log\kappa(L)$ (\lean{Shared/Tm/Ar}, \lean{Main}).
\end{proof}

\subsection{Conclusion of the count}

\begin{proof}[Proof of Proposition~\ref{prop:torus}]
Let $h_1$ be the number of classes of invariant $Y_1$-valued divisors on $S$ modulo $(Y\otimes\mathcal P)^{\mathcal G}$. Pushing forward along the graph of $\Phi$ modulo $eW$ gives a sublattice $W'\subset W$ with $h(Y)\le h_1\,[(W'\otimes\mathcal D)^{\mathcal G}:N_{\mathcal G}(W'\otimes\mathcal P)]$, so $h(Y)\le h_1\,h(W')\exp(C(d+\log\varrho))$ (\lean{OrbitGeom/TLoss}, \lean{Shared/Tm/Loss}).

The regulator of every lattice of rank at most $n$ is at least $e^{-Cd}$. Indeed a unit congruent to $1$ modulo $4$ whose weighted logarithms are all less than $1$ in absolute value equals~$1$, and such units have index at most $4^{[L:\Q]}$. Minkowski's theorem then bounds the covolume for each model, and the comparison with models extends this to all lattices (\lean{Shared/Tm/Low}, \lean{Low2}).

Apply the lower bound of Lemma~\ref{lem:mass} to $Y$, the upper bound to $W'$, each with $\varepsilon/2$, and the lower bound for $\operatorname{Reg}(W')$. This gives $\log(h_1\operatorname{Reg}(Y))\ge(\tfrac{r-q}2-\varepsilon)\log\delta-C(d+\log\varrho)$.

Choose one divisor in each of the $h_1$ classes and a maximal set of vectors that are separated modulo the logarithms of the points with trivial divisor. Since only boundedly many coordinates are nonzero, comparing volumes shows that this set has at least $\operatorname{Reg}(Y)(4(1+s))^{-n^2}$ elements. No two distinct products of the two sets are $s$-near (\lean{Shared/Tm/Sep}, \lean{Cnt}, \lean{Asm}).
\end{proof}

\section{Balanced products of residues}\label{sec:res}

For a number field $K$ let $\zeta_K$ be its Dedekind zeta function and $\kappa(K)$ its residue at~$1$. Put $\operatorname{size}(K)=[K:\Q]+\log\abs{\disc K}+1$.

\begin{proposition}\label{prop:res}
For all $n,B$ and $\varepsilon>0$ there is $C\ge 0$ such that for every Galois extension $L/k$ of degree at most $n$ and all integers $c_H$, indexed by the subgroups $H$ of $\Gal(L/k)$, with $\sum_H c_H=0$ and $\sum_H\abs{c_H}\le B$,
\[
\prod_H\kappa(L^H)^{c_H}\ge e^{-C[k:\Q]}\abs{\disc L}^{-\varepsilon}.
\]
\end{proposition}

It suffices to show that $\abs{\log\kappa(L)-\log\kappa(F)}\le v\log\abs{\disc L}+C[L:\Q]$ for every Galois extension $L/F$ of degree $h\le n$ and every fixed $v\in(0,1]$. This comparison needs no separate treatment of exceptional zeros of the kind used in the Brauer--Siegel theorem~\cite[Section~2]{Sta74}.

For $u>0$ write $A_K(u)=-(\zeta_K'/\zeta_K)(1+u)$ and $Q_K(u)=\log(u\,\zeta_K(1+u))$, so that $Q_K'(u)=1/u-A_K(u)$ and $Q_K(u)\to\log\kappa(K)$ as $u\to 0$.

\subsection{The shape near the pole}

\begin{lemma}\label{lem:shape}
There is $c$ such that for every number field $K$ and $E\ge\operatorname{size}(K)^c$ there is $b>0$ with
\[
\Bigl\lvert Q_K'(u)-\frac1{u+b}\Bigr\rvert\le\frac{2b}{(u+b)^2}+200E\qquad\text{for }0<u\le\frac1{16E}.
\]
\end{lemma}

\begin{proof}
Hecke's integral representation continues $(s-1)\zeta_K(s)$ holomorphically to $\operatorname{Re}s>0$, with growth controlled in terms of $\operatorname{size}(K)$ (\lean{Shared/Zf}; see Appendix~\ref{app:lean}). Landau's lemma, in the form available in TauCeti~\cite{TauCeti}, expresses $Q_K'(u)$ for $0<u\le 1$ as $\sum_\rho\operatorname{Re}(1+u-\rho)^{-1}$ over the nearby zeros $\rho$, up to an error polynomial in $\operatorname{size}(K)$ (\lean{Shared/Res/Zeta}).

All terms are nonnegative and their sum is at most $1/u+E$. Put $t=1/(16E)$. Each zero within distance $t$ of $1$ contributes at least $1/(5t)$ at $u=4t$, so there is at most one such zero. A zero farther away contributes, for $u\le t$, at most nine times its value at $u=t$, so together these contribute $O(E)$. Let $b$ be the distance from $1$ to the nearby zero, or $t$ if there is none. The contribution of one zero at distance $b$ differs from $1/(u+b)$ by at most $2b/(u+b)^2$ (\lean{Shared/Res/Model}).
\end{proof}

\subsection{The determinant method}
For an automorphism $g$ of $L$ and a rational prime $p$ let $w_g(p)=\sum_{\mathfrak P}\log N\mathfrak P$, the sum running over the primes $\mathfrak P$ of $L$ above $p$ at which $x^p\equiv g(x)\pmod{\mathfrak P}$ for all $x\in\mathcal O_L$.

The bound below uses the derivative determinant of Green~\cite{Gre26}, the auxiliary inert prime suggested by Pratt in the comments on Tao's blog~\cite{Tao26}, and the proof of nonvanishing over finite fields of van Dijk~\cite{vD26}. That code follows the exposition~\cite{Tenth26}, which also builds on a comment of Silberman in the same thread. These attributions are taken from Murphy's repository~\cite{Mur26}, from which the corresponding Lean code is adapted. Kominers~\cite{Kom26} extended the method to Galois extensions of $\Q$, and Banks observed that it also runs over a general base field~\cite[Remark~7.1]{Ban26}; we know the work of Kominers through~\cite[Section~1]{Ban26}. Banks obtains an effective Brauer--Siegel theorem for Galois extensions of a fixed base field by a related argument~\cite[Theorem~1.3]{Ban26}.

\begin{lemma}\label{lem:frob}
For every $n$ there is $C$ such that for every nontrivial automorphism $g$ of a number field $L$ and every $u>0$,
\[
\sum_p\frac{w_g(p)}{p^{1+u}}\le\Bigl(1+\frac1{4(n+1)}\Bigr)\frac1u+C\operatorname{size}(L)^8.
\]
\end{lemma}

\begin{proof}
Let $\ell=[L:\Q]$ and choose a primitive element $\theta\in\mathcal O_L$ of house at most $2^{\ell+2}\abs{\disc L}$. Discard the primes dividing the norm of $g(\theta)-\theta$; their contribution is polynomial in $\operatorname{size}(L)$. Every remaining prime $\mathfrak P$ counted by $w_g(p)$ has norm at least $p^2$.

Fix a remaining prime $P$ with $w_g(P)>0$, large compared with a fixed power of $\operatorname{size}(L)$, and put $S=\lfloor aP/\ell\rfloor$ for a small fixed $a>0$. As nodes take the elements $x_i=\sum_{j<\ell}c_j\theta^j$ with $0\le c_j<T$, where $T$ is least with $T^\ell\ge P$. Their conjugates are bounded by some $U$ with $\ell\log U\le\log P+O(\ell^2\operatorname{size}(L))$. Consider the matrix with rows $(i,j)\in\{0,\dots,P-1\}\times\{0,\dots,S-1\}$, columns given by a node $x$ and an order $o<S$, and entries $\partial^o(X^iY^j)$ evaluated at $(x,g(x))$, the derivative acting on~$X$.

Modulo a prime $\mathfrak P$ above $P$ at which $g$ is Frobenius we have $g(x)\equiv x^P$, and distinct nodes stay distinct because the norm of their difference is less than $N\mathfrak P$. A vanishing combination of rows would give a polynomial $\sum c_{ij}X^{i+Pj}$ of degree less than $PS$ vanishing to order $S$ at $T^\ell\ge P$ points. Hence some maximal minor $\mathcal M$ is nonzero.

For each prime $p$ replace row $(i,j)$ by the combination corresponding to $X^{i-pe}(X^p-Y)^eY^j$ with $e=\min(\lfloor i/p\rfloor,S-1-j)$. This unipotent change preserves $\mathcal M$, and the new row and its derivatives are divisible by $\mathfrak P^e$ whenever $g$ is Frobenius at $\mathfrak P$ above~$p$. The total exponent $e_p$ satisfies $2e_p\ge SP(P-p)/p-P^3/(3p^2)-P^2/(2p)$. Comparing $\sum_p e_pw_g(p)\le\log\abs{N\mathcal M}$ with the upper bound $\log\abs{N\mathcal M}\le\ell PS((S+2)\log P+\tfrac{P+S}2\log U)$ gives, for the primes between a threshold polynomial in $\operatorname{size}(L)$ and~$P$,
\[
\sum_{p\le P}\frac{w_g(p)}p\le(1+16a)\log P+O(\ell^2\operatorname{size}(L)).
\]
Smaller primes contribute polynomially. Partial summation turns this into the stated bound (\lean{Shared/Res/Dt}, \lean{DtNum}, \lean{Det}, \lean{Mass}, \lean{Abel}).
\end{proof}

\begin{lemma}\label{lem:compare}
For every $n$ there is $C$ such that for every Galois extension $L/F$ of degree $h\le n$ and $u>0$,
\[
A_L(u)\le hA_F(u)+C\operatorname{size}(L)^8,\qquad hA_F(u)\le A_L(u)+\frac{h-1/2}u+C\operatorname{size}(L)^8.
\]
\end{lemma}

\begin{proof}
Proper prime powers contribute $O([K:\Q])$ to $A_K$. Above each prime of $F$ of absolute degree one there are at most $h$ such primes of $L$, which gives the first inequality. For the second, the same prime $\mathfrak p$ of $F$ satisfies $h\log p\le\sum_{\mathfrak P\mid\mathfrak p}\abs{\{g:g\text{ is Frobenius at }\mathfrak P\}}\log N\mathfrak P$, since this set is a coset of the inertia group. Thus $h$ times the contribution of degree one primes to $A_F$ is at most $\sum_{g\in\Gal(L/F)}\sum_pw_g(p)p^{-1-u}$. The term $g=1$ is at most $A_L(u)$, and Lemma~\ref{lem:frob} bounds the other $h-1$ terms (\lean{Shared/Res/Frob}, \lean{Final}).
\end{proof}

\subsection{An upper bound}

\begin{lemma}\label{lem:upper}
For every $v\in(0,1]$ there is $C$ such that $\log\zeta_K(1+u)\le\log(1/u)+v\log\abs{\disc K}+C[K:\Q]$ for every number field $K$ and $0<u\le v$.
\end{lemma}

\begin{proof}
Let $\Theta$ be the theta series of an ideal on Hecke's fundamental cone and $y$ the normalized volume parameter. The excess $\psi=y\Theta-1$ is nonnegative and does not decrease under dilation, by Poisson summation. Hence the part of the Mellin transform of $\Theta-1$ over $y\le 1$ at exponent $u$ is at most $O(1/u)$ times the mass of $\psi$ on $(1/2,1]$, which is controlled by the transform at exponent~$v$. Summing over ideal classes, the completed zeta function at $1+u$ is at most $54/u$ times its value at $1+v$. The ratio of the completing factors, which include $\abs{\disc K}^{s/2}$, costs $v\log\abs{\disc K}+O([K:\Q])$, and $\log\zeta_K(1+v)=O_v([K:\Q])$ by a crude comparison with $\sum_m m^{-1-v}\log m$ (\lean{Shared/Res/Growth}, \lean{Upper}).
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of Proposition~\ref{prop:res}]
Apply Lemma~\ref{lem:shape} to $L$ and $F$ with a common $E$ polynomial in $\operatorname{size}(L)$, giving distances $b$ and~$b'$. Choose a scale $s\le v/2$ that is a small multiple, depending on $n$, of the reciprocal of the combined error. Integrating the model gives $Q(s)-\log\kappa=\log(s/\min(b,s))+O(1)$.

The two truncated distances are comparable. Suppose $b'<s$ and evaluate at $u=Cb'$ for a large constant $C$ depending on~$n$. There $A_F(u)\le 3b'/u^2+O(E)$, so by Lemma~\ref{lem:compare} $A_L(u)$ is well below $1/u$, which forces $b\le C'b'$. Conversely, if $b<s$ then at $u=Cb$ we have $hA_F(u)\le(h-\tfrac12)/u+O(b/u^2+E)$, so $A_F(u)\le(1-\tfrac1{2h})/u$ up to small errors and $b'\le C'b$.

By Lemma~\ref{lem:upper}, $0\le\log\zeta(1+s)\le\log(1/s)+\tfrac v2\log\abs{\disc L}+O([L:\Q])$ for both fields. Since $\log\kappa=\log\zeta(1+s)+\log\min(b,s)+O(1)$ and $\log(1/s)=O(\log\operatorname{size}(L))$, the difference of the two logarithms of residues is at most $v\log\abs{\disc L}+O([L:\Q])$. In the balanced product replace each $\kappa(L^H)$ by $\kappa(L^H)/\kappa(L)$ and take $v=\min(1,\varepsilon/(B+1))$ (\lean{Shared/Res/Model}, \lean{Final}).
\end{proof}

\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

\subsection{Code and verification}
The Lean formalization is available at the commit cited in~\cite{Repo}. It uses Lean v4.36.0 and Mathlib~\cite{Mathlib} at commit \texttt{fc4f59e577feb1a49566\allowbreak{}71bc04ac18aaaf8cd842}, and includes 1,879 modules of the TauCeti library~\cite{TauCeti} taken from commit \texttt{d91980bdc255e6e50506\allowbreak{}be147ad9bcb88eb9fcc0}. The file \lean{Challenge\allowbreak{}.lean} contains the definitions of Section~\ref{sec:setting} and the statement of Theorem~\ref{thm:main}, and imports only Mathlib. The proof is in \lean{Solution\allowbreak{}.lean} and in the 807 modules under the directory \lean{ThinPart}; together with \lean{Challenge\allowbreak{}.lean} these files have 155,753 lines, headers included. The development is too large to accompany this paper. The ancillary file \lean{anc/\allowbreak{}lean/\allowbreak{}Challenge\allowbreak{}.lean} is a copy of the definitions and the statement, and the full proof is at the cited commit.

The script \lean{scripts/\allowbreak{}verify\allowbreak{}.sh} of the repository confirms that all dependencies are at their pinned commits and runs \lean{lake comparator}. This tool checks that the proof establishes the stated theorem and depends on no axioms other than \lean{propext}, \lean{Quot\allowbreak{}.sound} and \lean{Classical\allowbreak{}.choice}. In the default mode of the script, which was run on 2 January 2027, the proof is replayed through Lean's kernel and through the independent kernel \lean{con-ron}.

The module \lean{Sanity} contains checks on the meaning of the definitions. It shows that $\mathfrak{sl}_2(\R)$ is admissible and $\mathfrak{so}_3$ is not, that the data of Definition~\ref{def:cong} exist for $\mathrm{PSL}_2(\R)$ with a unipotent translation in the congruence subgroup, that the distance is left invariant, and that the thin part agrees with the description by balls, contains the singular locus and descends to the quotient. This module is built with the project and lies outside the comparison.

\subsection{Table of correspondences}
Table~\ref{tab:lean} lists, for each numbered statement, the Lean declarations that express or prove it. Files are given relative to \lean{ThinPart}, except \lean{Solution}. Declarations lie in the namespace named after the first component of their path, or in \lean{ThinPart} for \lean{Definitions} and \lean{Solution}. The ancillary file \lean{anc/\allowbreak{}correspondence\allowbreak{}.csv} gives full names and line numbers. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, \emph{composition} that the fact follows from the listed declarations by elementary steps or that the declaration is one step of the argument, and \emph{cited} that the fact is known from the literature.

{\footnotesize
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Paper & Lean declarations & Files \\
\midrule
\endfirsthead
\toprule
Paper & Lean declarations & Files \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:main} & \lean{power\_\allowbreak{}saving\_\allowbreak{}thin\_\allowbreak{}part}, \lean{Amb\allowbreak{}.power\_\allowbreak{}savingR}, \lean{power\_\allowbreak{}saving\_\allowbreak{}of\_\allowbreak{}bounds} & \lean{Solution}, \lean{Shared/\allowbreak{}Level}, \lean{GapTheory/\allowbreak{}Assembly} \\
Definition~\ref{def:group} & \lean{IsAdmissible}, \lean{AdjointGroup}, \lean{IsMaxCompact}, \lean{IsNormalizedHaar} & \lean{Definitions} \\
Definition~\ref{def:thin} & \lean{IsInvMetric}, \lean{dist}, \lean{thinPart} & \lean{Definitions} \\
Definition~\ref{def:cong} & \lean{ContainsCongruenceSubgroup}, \lean{coverGroup}, \lean{congruenceSet}, \lean{Arith} & \lean{Definitions}, \lean{Shared/\allowbreak{}Defs} \\
Lemma~\ref{lem:oplen} & \lean{exists\_\allowbreak{}thinPart\_\allowbreak{}subset}, \lean{exists\_\allowbreak{}measure\_\allowbreak{}opLen\_\allowbreak{}le} & \lean{OrbitGeom/\allowbreak{}OpLen} \\
Proposition~\ref{prop:rat} & \lean{RationalC}, \lean{Rat}, \lean{rational}, \lean{Proj\allowbreak{}.exists\_\allowbreak{}lattice\_\allowbreak{}of\_\allowbreak{}finiteIndex\_\allowbreak{}real}, \lean{exists\_\allowbreak{}lattice\_\allowbreak{}of\_\allowbreak{}finiteIndex} & \lean{Shared/\allowbreak{}Defs}, \lean{LieArith/\allowbreak{}RationalC}, \lean{LieArith/\allowbreak{}OvergroupReal}, \lean{LieArith/\allowbreak{}Overgroup} \\
Definition~\ref{def:good} & \lean{Rat\allowbreak{}.goodR} & \lean{Shared/\allowbreak{}Level} \\
Proposition~\ref{prop:red} & \lean{ReductionR}, \lean{reductionR} & \lean{Shared/\allowbreak{}Level} \\
Proposition~\ref{prop:deg} & \lean{DegreeC}, \lean{degreeC}, \lean{reductionC} & \lean{Shared/\allowbreak{}Defs}, \lean{GapTheory/\allowbreak{}AdjDegree}, \lean{GapTheory/\allowbreak{}AdjReduction} \\
Proposition~\ref{prop:arith} & \lean{GoodR}, \lean{goodR\_\allowbreak{}of\_\allowbreak{}save}, \lean{interp\_\allowbreak{}log} & \lean{Shared/\allowbreak{}Level}, \lean{Shared/\allowbreak{}Glue} \\
Lemma~\ref{lem:selfadj} & \lean{exists\_\allowbreak{}selfAdj\_\allowbreak{}coords}, \lean{eventually\_\allowbreak{}iso} & \lean{GapTheory/\allowbreak{}MinBracket}, \lean{GapTheory/\allowbreak{}Rigidity} \\
Lemma~\ref{lem:drift} & \lean{exists\_\allowbreak{}contraction} & \lean{GapTheory/\allowbreak{}Drift} \\
Lemma~\ref{lem:walk} & \lean{CartanFam\allowbreak{}.exists\_\allowbreak{}walk}, \lean{CartanFam}, \lean{CartanFam\allowbreak{}.sratio\_\allowbreak{}inv}, \lean{CartanFam\allowbreak{}.sratio\_\allowbreak{}carries} & \lean{GapTheory/\allowbreak{}CartanWalk} \\
Lemma~\ref{lem:density} & \lean{DensityC}, \lean{density}, \lean{CartanFam\allowbreak{}.not\_\allowbreak{}moves\_\allowbreak{}of\_\allowbreak{}lattice} & \lean{Shared/\allowbreak{}Defs}, \lean{GapTheory/\allowbreak{}AdjDensity}, \lean{GapTheory/\allowbreak{}Density} \\
Proposition~\ref{prop:gap} & \lean{CartanFam\allowbreak{}.exists\_\allowbreak{}gap}, \lean{Walk\allowbreak{}.schur} & \lean{GapTheory/\allowbreak{}UniformGap}, \lean{GapTheory/\allowbreak{}Schur} \\
Lemma~\ref{lem:expand} & \lean{GapOp\allowbreak{}.familyExpands} & \lean{GapTheory/\allowbreak{}Growth} \\
Lemma~\ref{lem:env} & \lean{EnvBridge\allowbreak{}.moves} & \lean{GapTheory/\allowbreak{}EnvGap} \\
Lemma~\ref{lem:absred} & \lean{reduction\_\allowbreak{}of\_\allowbreak{}le} & \lean{GapTheory/\allowbreak{}Reduction} \\
Lemma~\ref{lem:escape} & \lean{Rat\allowbreak{}.exists\_\allowbreak{}tuple\_\allowbreak{}goodR} & \lean{Shared/\allowbreak{}Level} \\
Lemma~\ref{lem:bhc} & \lean{packing\_\allowbreak{}ordStab} & \lean{LieArith/\allowbreak{}OrderLat} \\
Lemma~\ref{lem:index} & \lean{finCov\_\allowbreak{}congK}, \lean{finCov\_\allowbreak{}autL} & \lean{LieArith/\allowbreak{}IsoIndex}, \lean{LieArith/\allowbreak{}Inner} \\
Lemma~\ref{lem:commens} & \lean{finiteIndex\_\allowbreak{}congG} & \lean{LieArith/\allowbreak{}RationalC} \\
Lemma~\ref{lem:places} & \lean{PlacesC}, \lean{places} & \lean{Shared/\allowbreak{}Defs}, \lean{OrbitGeom/\allowbreak{}PlacesC} \\
Lemma~\ref{lem:law} & \lean{exists\_\allowbreak{}unitary\_\allowbreak{}law}, \lean{CTree\allowbreak{}.law} & \lean{GapTheory/\allowbreak{}UnitaryLaw}, \lean{GapTheory/\allowbreak{}AlmostLaw} \\
Lemma~\ref{lem:height} & \lean{ArithTrace\allowbreak{}.degree\_\allowbreak{}le}, \lean{degree\_\allowbreak{}of\_\allowbreak{}dim} & \lean{GapTheory/\allowbreak{}HeightGap}, \lean{GapTheory/\allowbreak{}AdjDegree} \\
Lemma~\ref{lem:witness} & \lean{exists\_\allowbreak{}defect\_\allowbreak{}ne\_\allowbreak{}rat}, \lean{ArithTrace\allowbreak{}.exists\_\allowbreak{}defect\_\allowbreak{}ne} & \lean{GapTheory/\allowbreak{}AdjWitness}, \lean{GapTheory/\allowbreak{}InfWitness} \\
Definition~\ref{def:delta} & \lean{normz}, \lean{Rat\allowbreak{}.idx} & \lean{OrbitGeom/\allowbreak{}Normz}, \lean{Shared/\allowbreak{}Split} \\
Lemma~\ref{lem:idx} & \lean{idx\_\allowbreak{}ne\_\allowbreak{}zero} & \lean{LieArith/\allowbreak{}IdxFin} \\
Definition~\ref{def:rich} & \lean{RichFam}, \lean{EFam}, \lean{famSet} & \lean{OrbitGeom/\allowbreak{}RichFam}, \lean{OrbitGeom/\allowbreak{}Orbits} \\
Lemma~\ref{lem:richfam} & \lean{exists\_\allowbreak{}richFam} & \lean{OrbitGeom/\allowbreak{}RichFam} \\
Lemma~\ref{lem:rigid} & \lean{exists\_\allowbreak{}aut\_\allowbreak{}of\_\allowbreak{}rich} & \lean{OrbitGeom/\allowbreak{}Rigid} \\
Lemma~\ref{lem:tuplevol} & \lean{TupleVolC}, \lean{tupleVol} & \lean{Shared/\allowbreak{}Defs}, \lean{OrbitGeom/\allowbreak{}TupleVolC} \\
Lemma~\ref{lem:count} & \lean{card\_\allowbreak{}fam\_\allowbreak{}le}, \lean{orbExp\_\allowbreak{}le}, \lean{card\_\allowbreak{}in\_\allowbreak{}class\_\allowbreak{}le} & \lean{OrbitGeom/\allowbreak{}Orbits}, \lean{LieArith/\allowbreak{}FamCount} \\
Proposition~\ref{prop:orb} & \lean{exists\_\allowbreak{}meas\_\allowbreak{}richSet\_\allowbreak{}le}, \lean{OrbLe} & \lean{OrbitGeom/\allowbreak{}Orbits} \\
Proposition~\ref{prop:save} & \lean{SaveC}, \lean{save\_\allowbreak{}of\_\allowbreak{}shell}, \lean{conclude\_\allowbreak{}of\_\allowbreak{}shell}, \lean{OrbLe\allowbreak{}.of\_\allowbreak{}subgroup}, \lean{topB\_\allowbreak{}of\_\allowbreak{}charB} & \lean{Shared/\allowbreak{}Level}, \lean{LevelTheory/\allowbreak{}ShellSave}, \lean{Shared/\allowbreak{}Join2}, \lean{OrbitGeom/\allowbreak{}SubFix}, \lean{LevelTheory/\allowbreak{}CharTop} \\
Proposition~\ref{prop:base} & \lean{BaseR}, \lean{ProbeR}, \lean{baseR\_\allowbreak{}all} & \lean{Shared/\allowbreak{}Level}, \lean{Shared/\allowbreak{}Join} \\
Lemma~\ref{lem:reg} & \lean{regTest}, \lean{exists\_\allowbreak{}rfr\_\allowbreak{}of\_\allowbreak{}regTest}, \lean{Lat\allowbreak{}.regProbe} & \lean{LieArith/\allowbreak{}Reg}, \lean{GapTheory/\allowbreak{}CoreMod} \\
Lemma~\ref{lem:mod} & \lean{Lat\allowbreak{}.exists\_\allowbreak{}hasMod}, \lean{Lat\allowbreak{}.exists\_\allowbreak{}seed} & \lean{GapTheory/\allowbreak{}CoreMod}, \lean{GapTheory/\allowbreak{}CoreSeed} \\
Lemma~\ref{lem:model} & \lean{HW\allowbreak{}.coreModel} & \lean{WeightModel/\allowbreak{}Glob} \\
Lemma~\ref{lem:recog} & \lean{Cv\allowbreak{}.Coef\allowbreak{}.Idn}, \lean{Cv\allowbreak{}.Rep\allowbreak{}.Coef\allowbreak{}.Ok\allowbreak{}.idn}, \lean{Cv\allowbreak{}.Rep\allowbreak{}.Coef\allowbreak{}.Ok\allowbreak{}.mem\_\allowbreak{}of\_\allowbreak{}idn} & \lean{LieArith/\allowbreak{}CvRec}, \lean{LieArith/\allowbreak{}CvWit} \\
Lemma~\ref{lem:transfer} & \lean{Tr\allowbreak{}.exists\_\allowbreak{}cover\_\allowbreak{}transfer} & \lean{Shared/\allowbreak{}Tr/\allowbreak{}Main} \\
Lemma~\ref{lem:covidx} & \lean{Asm\allowbreak{}.kitC}, \lean{Asm\allowbreak{}.shellC\_\allowbreak{}of\_\allowbreak{}kit} & \lean{Shared/\allowbreak{}Asm/\allowbreak{}Core}, \lean{Shared/\allowbreak{}Asm/\allowbreak{}Main} \\
Definition~\ref{def:shell} & \lean{Sh\allowbreak{}.Shell} & \lean{LevelTheory/\allowbreak{}Shell} \\
Proposition~\ref{prop:shell} & \lean{Asm\allowbreak{}.shellC}, \lean{Flt\allowbreak{}.filtC} & \lean{Shared/\allowbreak{}Asm/\allowbreak{}Core}, \lean{GapTheory/\allowbreak{}CoreFilt} \\
Lemma~\ref{lem:gen} & \lean{Gen\allowbreak{}.Gal\allowbreak{}.Cyc\allowbreak{}.wd} & \lean{Shared/\allowbreak{}Gen/\allowbreak{}Main} \\
Lemma~\ref{lem:absorb} & \lean{Cv\allowbreak{}.At\allowbreak{}.absorb1}, \lean{Cv\allowbreak{}.exists\_\allowbreak{}abs1} & \lean{LieArith/\allowbreak{}CvLoc1}, \lean{LieArith/\allowbreak{}CvAbs1} \\
Proposition~\ref{prop:approx} & \lean{approxC} & \lean{Shared/\allowbreak{}Exp/\allowbreak{}Final} \\
Lemma~\ref{lem:wit} & \lean{Loc\allowbreak{}.witProbe} & \lean{LevelTheory/\allowbreak{}RegWit} \\
Lemma~\ref{lem:graded} & \lean{cntLe\_\allowbreak{}cong}, \lean{Graded\allowbreak{}.bound} & \lean{LevelTheory/\allowbreak{}MatGraded}, \lean{LevelTheory/\allowbreak{}Graded} \\
Lemma~\ref{lem:fraczyk} & \lean{RegTor\allowbreak{}.norm\_\allowbreak{}le}, \lean{fraczyk\_\allowbreak{}bound} & \lean{LevelTheory/\allowbreak{}CharTop}, \lean{LevelTheory/\allowbreak{}Fraczyk} \\
Lemma~\ref{lem:rootdeg} & \lean{RootTorus\allowbreak{}.le\_\allowbreak{}deg} & \lean{LevelTheory/\allowbreak{}RootTorus} \\
Lemma~\ref{lem:chartop} & \lean{card\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}charB} & \lean{LevelTheory/\allowbreak{}CharTop} \\
Lemma~\ref{lem:locchar} & \lean{Loc\allowbreak{}.charB\_\allowbreak{}of}, \lean{Loc\allowbreak{}.large\_\allowbreak{}walls}, \lean{Loc\allowbreak{}.large\_\allowbreak{}rootAt} & \lean{LevelTheory/\allowbreak{}LocChar}, \lean{LevelTheory/\allowbreak{}TorWall}, \lean{LevelTheory/\allowbreak{}RootGrp} \\
Lemma~\ref{lem:chain} & \lean{fixB\_\allowbreak{}chainIdx} & \lean{LevelTheory/\allowbreak{}LevelChain} \\
Proposition~\ref{prop:lvl} & \lean{LvlSys\allowbreak{}.exists\_\allowbreak{}level\_\allowbreak{}le} & \lean{LevelTheory/\allowbreak{}LvlSys} \\
Lemma~\ref{lem:pack} & \lean{Tor\allowbreak{}.exists\_\allowbreak{}le\_\allowbreak{}vol} & \lean{Shared/\allowbreak{}Tor/\allowbreak{}Vol} \\
Proposition~\ref{prop:quat} & \lean{quat} & \lean{GapTheory/\allowbreak{}Quat} \\
Lemma~\ref{lem:qframe} & \lean{exists\_\allowbreak{}qframe}, \lean{QFrame} & \lean{GapTheory/\allowbreak{}QGauge} \\
Lemma~\ref{lem:supply} & \lean{Bud\allowbreak{}.supply}, \lean{supply\_\allowbreak{}split'}, \lean{supply\_\allowbreak{}div'} & \lean{GapTheory/\allowbreak{}QNum}, \lean{GapTheory/\allowbreak{}QSplit}, \lean{GapTheory/\allowbreak{}QDiv} \\
Lemma~\ref{lem:coll} & \lean{QFrame\allowbreak{}.card\_\allowbreak{}coll}, \lean{exists\_\allowbreak{}lifts}, \lean{card\_\allowbreak{}coll\_\allowbreak{}le'} & \lean{GapTheory/\allowbreak{}QColl}, \lean{GapTheory/\allowbreak{}QOver2} \\
Proposition~\ref{prop:basehigh} & \lean{base} & \lean{LevelTheory/\allowbreak{}Base} \\
Lemma~\ref{lem:aniso} & \lean{aniso\_\allowbreak{}of\_\allowbreak{}atest}, \lean{elemC} & \lean{LieArith/\allowbreak{}Probe}, \lean{LieArith/\allowbreak{}Elem} \\
Lemma~\ref{lem:aux} & \lean{nonempty\_\allowbreak{}auxW\_\allowbreak{}of\_\allowbreak{}smallC}, \lean{smallC\_\allowbreak{}rsysOf} & \lean{LieArith/\allowbreak{}Datum} \\
Lemma~\ref{lem:real} & \lean{Tor\allowbreak{}.realC} & \lean{Shared/\allowbreak{}Tor/\allowbreak{}Real} \\
Lemma~\ref{lem:geom} & \lean{TG\allowbreak{}.exists\_\allowbreak{}geom} & \lean{LevelTheory/\allowbreak{}TorGeom} \\
Proposition~\ref{prop:torus} & \lean{Tm\allowbreak{}.torusC} & \lean{Shared/\allowbreak{}Tm/\allowbreak{}Torus} \\
Lemma~\ref{lem:fam} & \lean{Tor\allowbreak{}.exists\_\allowbreak{}full\_\allowbreak{}fam} & \lean{OrbitGeom/\allowbreak{}TFull} \\
Lemma~\ref{lem:normidx} & \lean{Tor\allowbreak{}.Dev\allowbreak{}.bound\_\allowbreak{}all}, \lean{Tor\allowbreak{}.Good\allowbreak{}.nrm\_\allowbreak{}idx\_\allowbreak{}le}, \lean{Tm\allowbreak{}.exists\_\allowbreak{}gmb\_\allowbreak{}le} & \lean{OrbitGeom/\allowbreak{}TGood}, \lean{OrbitGeom/\allowbreak{}TNrm}, \lean{Shared/\allowbreak{}Tm/\allowbreak{}Gmb} \\
Lemma~\ref{lem:mass} & \lean{Tm\allowbreak{}.exists\_\allowbreak{}mass\_\allowbreak{}bounds} & \lean{Shared/\allowbreak{}Tm/\allowbreak{}Main} \\
Proposition~\ref{prop:res} & \lean{residueC} & \lean{Shared/\allowbreak{}Res/\allowbreak{}Final} \\
Lemma~\ref{lem:shape} & \lean{Res\allowbreak{}.exists\_\allowbreak{}model\_\allowbreak{}data} & \lean{Shared/\allowbreak{}Res/\allowbreak{}Zeta} \\
Lemma~\ref{lem:frob} & \lean{Res\allowbreak{}.exists\_\allowbreak{}dser\_\allowbreak{}fw\_\allowbreak{}le} & \lean{Shared/\allowbreak{}Res/\allowbreak{}Mass} \\
Lemma~\ref{lem:compare} & \lean{Res\allowbreak{}.exists\_\allowbreak{}compare} & \lean{Shared/\allowbreak{}Res/\allowbreak{}Final} \\
Lemma~\ref{lem:upper} & \lean{Res\allowbreak{}.exists\_\allowbreak{}log\_\allowbreak{}zeta\_\allowbreak{}le} & \lean{Shared/\allowbreak{}Res/\allowbreak{}Upper} \\
\end{longtable}}

\subsection{Differences between the text and the formal statements}

\emph{Scale of the metric.} Besides invariance of the metric, the formal theorem assumes the condition \lean{IsNormalizedMetric}, which was meant to express that the Riemannian volume agrees with the quotient of $\mu$ by the probability measure on~$K$. Let $u$ be a basis of $\kk$ and $w$ a $Q$-orthonormal basis of a complement, and let the Haar measure $\nu$ of $K$ have density one in the coordinates~$u$. The condition asks that $\mu$ have density $\nu(K)$ in the coordinates $(u,w)$, where the intended normalization asks for $1/\nu(K)$. Since $u$ may be rescaled and $\dim K\ge 1$ for every group under consideration, every invariant metric satisfies the condition as written, including every correctly normalized one. The proof stores the hypothesis and does not use it, and the constants are chosen after the metric. Theorem~\ref{thm:main} therefore omits the condition.

\emph{Encoding of the main statement.} Lie algebras are given by structure constants in a fixed basis, and semisimplicity means that the Killing form is nondegenerate. The group $G$ is the subgroup generated by the identity component of $\Aut(\g)$, which coincides with that component. The volume form defining a Haar measure is recorded as its density at the identity in exponential coordinates, measured on small cubes; if the probability measure on the compact dual has density $a$, then $\mu$ has density $a/\abs{\det P}$. The Riemannian distance and all volumes are extended nonnegative reals. The formal theorem quantifies over every fundamental domain $F$ of $\Gamma$ in $G$ of finite measure, with $V=\mu(F)$ and with the volume of the thin part equal to the measure of the intersection of $F$ with its preimage. The homomorphisms in Definition~\ref{def:cong} are additive maps preserving the bracket, and the absolute simplicity of $\g_k$ encodes irreducibility.

\emph{Organization of the intermediate results.} The data fixed in Theorem~\ref{thm:main} are collected in a structure \lean{Amb}, the data of Definition~\ref{def:cong} in \lean{Arith} and the rational model of Proposition~\ref{prop:rat} in \lean{Rat}. Intermediate results are stated for an arbitrary \lean{Amb}, with distances measured by the operator length and with volumes computed on the chosen fundamental domain. Many of them are propositions whose names end in \lean{C} or \lean{R}. A declaration proving one of them often takes others as hypotheses, and all hypotheses used for the main theorem are discharged in the assembly. Where the text says that there is a constant $C$, the formal statement sometimes gives an explicit expression depending on the dimension of $\g$, or derives $C$ from the values of such an expression at $(R,d)=(0,1)$ and $(1,0)$. For several lemmas the text combines into one statement facts that Lean proves in separate declarations; these carry the relation \emph{composition}.

\emph{Abstract settings.} Lemma~\ref{lem:walk}, Proposition~\ref{prop:gap} and the core of Lemma~\ref{lem:density} are proved in Lean for an arbitrary group carrying a Cartan family, the last two with a right invariant measure. The counterpart of Lemma~\ref{lem:walk} produces the steps of the walk and the exponents defining $c_W$, and the symmetry and equivariance of $c_W$ are separate lemmas. Lemma~\ref{lem:expand} is stated for an arbitrary averaging operator with a contraction factor on a space with an isometric action. In Lemma~\ref{lem:absred} the formal conclusion holds with any upper bound in place of the volume of the good set. Lemma~\ref{lem:height} is proved for an arbitrary group with integral traces that come from unitary representations outside finitely many places, and is then applied to~$\Gamma$. Lemmas~\ref{lem:selfadj} and~\ref{lem:bhc} hold for every real semisimple Lie algebra, and Lemma~\ref{lem:rigid} for every rich set of automorphisms over a field of characteristic zero.

\emph{Envelopes over $k$.} Lemma~\ref{lem:richfam} is proved under the weaker assumption that the envelope over $k$ is full. The formal proof of Proposition~\ref{prop:deg} applies the analogue of Proposition~\ref{prop:red} for envelopes over $k$ directly.

\emph{Counting.} In place of a number of orbits, cosets or pairs, the formal versions of Lemmas~\ref{lem:count}, \ref{lem:graded}, \ref{lem:chartop}, \ref{lem:chain}, \ref{lem:pack} and~\ref{lem:coll} and of Proposition~\ref{prop:lvl} bound the cardinality of every finite set of representatives. The counterpart of Lemma~\ref{lem:count} allows $m$ families in each orbit and has an explicit exponent, which a second lemma bounds by $C(R+d)$.

\emph{The cover.} The exponent and the index in Lemma~\ref{lem:covidx} are part of the data assembled in \lean{Shared/\allowbreak{}Asm}; the index is first bounded in terms of $d$, the modulus $b$ and the discriminant of $L$, and then in terms of $R$, $d$ and~$\delta$. The structure corresponding to Definition~\ref{def:shell} has an optional subgroup of $\mathcal X$ to which the first and last properties refer; in the construction used here it is all of~$\mathcal X$. Lemma~\ref{lem:graded} is stated for an abstract valuation on a field, and Lemma~\ref{lem:locchar} combines three declarations, two of which hold in all sufficiently large characteristics.

\emph{Quaternions.} Proposition~\ref{prop:quat} is an instance of the covolume bound with a probe that imposes no condition. The losses in the counterparts of Lemmas~\ref{lem:supply} and~\ref{lem:coll} are explicit expressions in the norms of $a$, $b$ and $l$, which are bounded by $\E{C}$ in the proof of Proposition~\ref{prop:quat}.

\emph{Tori.} In the counterparts of Lemmas~\ref{lem:real} and~\ref{lem:geom}, divisors are written in coweight coordinates; logarithms and the abstract data of Proposition~\ref{prop:torus} use the values of the roots, as in the text. Lemma~\ref{lem:geom} is stated for every strongly regular element of $\Gamma$ whose torus is anisotropic and split by a Galois extension of bounded degree. The exponent $c$ in Proposition~\ref{prop:torus} is a natural number. The bounds of Lemma~\ref{lem:normidx} are proved for abstract modules with explicit constants, which are then estimated for the divisors on~$S$. Lemma~\ref{lem:mass} is proved for every mass that is calibrated on permutation lattices, that is, one that is within some $\Delta_0$ of $\log h+\log\operatorname{Reg}$ on permutation lattices. The formal bounds contain an additional term $C(\theta+\Delta_0)$, which for the mass used here is absorbed into $C(d+\log\varrho)$.

\emph{Numbering.} Numbers of lemmas and theorems in the comments of the Lean code refer to the earlier unpublished written proof.

\subsection{Code from other sources}
The proof builds on Mathlib~\cite{Mathlib} and on the TauCeti library~\cite{TauCeti}, the work of the TauCeti contributors, distributed under the Apache License~2.0. From TauCeti it uses, among other things, character tables, Artin induction, the density of primes in ideal classes, the classification of root systems and Landau's lemma. The included modules keep their names and copyright headers. In one file, \lean{TauCeti/\allowbreak{}NumberTheory/\allowbreak{}ClassFieldTheory/\allowbreak{}Brauer/\allowbreak{}MaximalUnramified}, the proof of one step of a private theorem was replaced so that Lean's kernel can check it again from an export; no statement or definition was changed. The TauCeti project has not reviewed or endorsed this work.

The following modules copy or adapt public code. Each file names its original and the changes made.
\begin{itemize}
\item \lean{BorelHarishChandra}, the proof of the theorem of Borel and Harish-Chandra, is copied from the directory \lean{lean/\allowbreak{}OAI/\allowbreak{}NumberTheory/\allowbreak{}ArithmeticGroups/\allowbreak{}Lattices} of~\cite{OAIMath} (Apache License~2.0), with renamed imports and proofs adapted to Lean v4.36.0 where needed.
\item \lean{Shared/\allowbreak{}Zf}, on the continuation of Dedekind zeta functions, is copied from the Lean code accompanying~\cite{ZetaNote}, written by Claude, copyright 2026 Anthropic PBC, dual-licensed under the MIT License or CC0~1.0. Each file carries the MIT notice; names were changed and notation was expanded.
\item \lean{Shared/\allowbreak{}Res/\allowbreak{}Dt}, \lean{DtNum} and \lean{Det}, on the derivative determinant method, are adapted from Murphy's development~\cite{Mur26} (Apache License~2.0), in part through~\cite{QuatPkg}.
\item Two lemmas in \lean{LevelTheory/\allowbreak{}Count} and parts of \lean{GapTheory/\allowbreak{}UnitaryLaw} are copied or adapted from~\cite{Gln} (Apache License~2.0).
\item One proof in \lean{LieArith/\allowbreak{}Reg}, that the Engel subalgebra of a regular element is a Cartan subalgebra, is copied from Johan Commelin's file \lean{Mathlib/\allowbreak{}Algebra/\allowbreak{}Lie/\allowbreak{}CartanExists} in~\cite{Mathlib}, copyright 2024 Johan Commelin (Apache License~2.0).
\end{itemize}

Two earlier Lean developments produced by AI agents in the same proof search contribute auxiliary code for classical facts. From~\cite{QuatPkg} come the modules under \lean{Quaternion} on quaternion algebras, strong approximation and the Hasse norm theorem, parts of \lean{LieArith/\allowbreak{}ClassNumber} and \lean{LieArith/\allowbreak{}Geom}, and the adaptation of the determinant method. From~\cite{SuperPkg} come modules on truncated power series and the Baker--Campbell--Hausdorff formula (\lean{LevelTheory/\allowbreak{}EC/\allowbreak{}Series}, \lean{BCH}, \lean{Gauge}, \lean{Bridge}, \lean{ExpCalc}, \lean{LieArith/\allowbreak{}CvSer}, \lean{CvBch}) and parts of \lean{LieArith/\allowbreak{}Hankel} and of \lean{Ultra}, \lean{RootGrp}, \lean{Count} and \lean{SpreadFin} in \lean{LevelTheory}, on ultraproducts, root groups and generation over finite fields. The main theorems of these two developments are not used. The code from both is under the same license as~\cite{Repo}. The modules \lean{LieArith/\allowbreak{}CvExp} and \lean{CvFilt}, on nilpotent exponentials, $\mathfrak{sl}_2$-triples and filtered matrices, come from an unpublished Lean development written by AI agents in the same search.

\section*{Statement on the use of AI}

This work was produced by AI agents in a multi-agent proof search set up by the submitter, who is responsible for its publication. No human mathematical contribution is claimed. Dates below are in US Eastern time.

\emph{Discovery and proof.} On 30 December 2026 an agent running on Grok was looking for quantitative bounds relating the level and the index of congruence subgroups, as a consequence of new proofs concerning Serre's congruence subgroup conjecture. Judging such bounds classical or covered by earlier work, it turned to a nearby quantitative question and chose the conjecture of Fr\k{a}czyk, Hurtado and Raimbault~\cite{FHR26}. Its log records that it checked the literature before designing the reduction, without listing what it read at that point. Its first draft, of the reduction, cites~\cite{FHR22,FHR26} together with older work on algebraic groups and property~(T). The same evening it completed an informal proof and then checked citations and the literature again. The record filed with that proof also lists~\cite{ABBGNRS,BH25,FL18,Fra21,GMSY26,UY15} and the paper of Fr\k{a}czyk and Gelander on infinite volume and infinite injectivity radius (arXiv:2101.00640). The log does not show whether these further works were read before or after the proof was drafted.

\emph{Formalization.} On 1 January 2027 a team of six agents running on Grok wrote the Lean proof. They kept the three-part plan of the informal proof and replaced its representation-theoretic spectral gap by a contracting walk and its arithmetic argument, based on the adelic trace formula, Prasad's volume formula and an analysis of exceptional zeros, by the route presented here. On 2 January 2027 further agents running on Grok packaged the repository: they split the proof into modules, renamed namespaces, added module headers, made small edits needed for that conversion, assembled the sanity checks and wrote the documentation.

\emph{Literature search.} AI agents searched the literature on 30 December 2026, with about 440 queries and lookups, and on 1 January 2027, with about 380. The searches covered arXiv, including full-text search and the listings of authors in the area; citing works in OpenAlex and Semantic Scholar; World Research State, Diderot, rStation, Zenodo, Hexagon, the Palomar registry, alphaXiv, aiXiv, HAL, DataCite, Left to Solve and LiuXiv; MathOverflow; more than 260 repositories of AI-produced proofs; GitHub; homepages of authors working on the subject; and the general web. Two shorter searches on 2 January 2027 checked arXiv, GitHub, recent preprints and repositories of AI-produced proofs; the last also covered Hexagon, Zenodo, rStation, DataCite, Crossref, aiXiv, the Palomar registry and the web. None found a proof or disproof of the statement, a new version of the closest papers, or a sequel to~\cite{GMSY26}. In the first of these shorter searches only the top results of broad queries were read, and its index of recent preprints mostly covers entries since 20 December 2026. The homepage of Finis could not be reached and the pages of Hurtado, Belolipetsky and Gekhtman were out of date, so their arXiv listings stood in. The paper~\cite{FHR22} was read in its arXiv versions. Two older papers on multiplicities, by Sarnak and Xue and the second paper of DeGeorge and Wallach, were seen only through later descriptions, as were~\cite{DW78,Gre26,Kom26,Ram64,Tao26,Tenth26,vD26}; the text indicates the source in each case. The search cannot exclude unpublished work.

\emph{Review.} Separate AI reviewers checked fidelity to the sources and novelty on 1 January 2027. Five further AI agents, independent of those that wrote the proof, each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof on 2 January 2027 in its form before packaging. On the same day two more AI agents checked the citations, provenance and metadata of the repository. No human expert has reviewed this work.

\emph{Writing.} An agent running on Grok wrote this paper from the Lean proof and its documentation, and checked its statements against the formalization.

\end{document}